\documentclass[a4paper,11pt]{article}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=22pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=false]{microtype}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{mapsto}{007C}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{hatwide}{02C6}
\pdfglyphtounicode{hatwider}{02C6}
\pdfglyphtounicode{hatwidest}{02C6}
\pdfglyphtounicode{tfm:msbm10/E}{1D53C}
\pdfglyphtounicode{tfm:msbm10/N}{2115}
\pdfglyphtounicode{tfm:msbm10/P}{2119}
\pdfglyphtounicode{tfm:msbm10/R}{211D}
\pdfglyphtounicode{tfm:lmsy10/G}{1D4A2}
\pdfglyphtounicode{tfm:lmsy10/H}{210B}
\pdfglyphtounicode{tfm:lmsy10/M}{2133}
\pdfglyphtounicode{tfm:lmsy10/N}{1D4A9}
\pdfglyphtounicode{tfm:lmsy10/P}{1D4AB}
\pdfglyphtounicode{tfm:lmsy10/R}{211B}
\pdfglyphtounicode{tfm:lmsy10/U}{1D4B0}
\pdfglyphtounicode{tfm:lmsy10/X}{1D4B3}
\pdfglyphtounicode{tfm:lmsy8/G}{1D4A2}
\pdfglyphtounicode{tfm:lmsy8/H}{210B}
\pdfglyphtounicode{tfm:lmsy8/M}{2133}
\pdfglyphtounicode{tfm:lmsy8/N}{1D4A9}
\pdfglyphtounicode{tfm:lmsy8/P}{1D4AB}
\pdfglyphtounicode{tfm:lmsy8/R}{211B}
\pdfglyphtounicode{tfm:lmsy8/U}{1D4B0}
\pdfglyphtounicode{tfm:lmsy8/X}{1D4B3}
\pdfglyphtounicode{tfm:lmsy6/G}{1D4A2}
\pdfglyphtounicode{tfm:lmsy6/H}{210B}
\pdfglyphtounicode{tfm:lmsy6/M}{2133}
\pdfglyphtounicode{tfm:lmsy6/N}{1D4A9}
\pdfglyphtounicode{tfm:lmsy6/P}{1D4AB}
\pdfglyphtounicode{tfm:lmsy6/R}{211B}
\pdfglyphtounicode{tfm:lmsy6/U}{1D4B0}
\pdfglyphtounicode{tfm:lmsy6/X}{1D4B3}
\usepackage{array,booktabs,tabularx,titlesec,needspace,fancyhdr,tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{182B40}
\definecolor{sea}{HTML}{006862}
\definecolor{rust}{HTML}{9B4120}
\definecolor{graytext}{HTML}{41596D}
\definecolor{linecol}{HTML}{AEC2C9}
\definecolor{cloud}{HTML}{EAF4F2}
\hypersetup{colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linecol}\leaders\hrule height .55pt\hfill}}

\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\color{sea}\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{sea}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 4pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{4pt}
\newtheoremstyle{result}{8pt plus 2pt}{6pt}{\normalfont}{}{\sffamily\bfseries\color{sea}}{.}{.6em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem*{cor}{Corollary}
\newtheorem*{prop}{Proposition}
\newtheorem*{remark}{Remark}
\newcommand{\mhead}[1]{\par\addvspace{5pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\bs}[1]{\textbf{\sffamily #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\oeis}[1]{\href{https://oeis.org/A#1}{\textsf{A#1}}}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\UN}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\EE}{\mathbb E}
\newcommand{\NN}{\mathbb N}
\newcommand{\PP}{\mathbb P}

\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\odd}{\mathrm{odd}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\pg}[1]{\hyperref[#1]{p.~\pageref*{#1}}}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\numberwithin{equation}{section}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\newcommand{\appendices}{\clearpage\appendix\renewcommand{\thesection}{\Alph{section}}\renewcommand{\theHsection}{app.\Alph{section}}}

\newcommand{\headname}{Fedor B. Lyudogovskiy}
\newcommand{\footname}{Rectangular Partitions and Distance Multiplicities}
\hypersetup{pdftitle={Rectangular Partitions, Unit Fractions and Distance Multiplicities},pdfauthor={Fedor B. Lyudogovskiy},pdfsubject={Partition graphs and the arithmetic of divisor ratios},pdflang={en-US},pdfkeywords={rectangular partitions, unit fractions, divisor ratios, multiplicative energy, local limit theorems, total variation}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Rectangular Partitions, Unit Fractions and Distance Multiplicities}{title}
\begin{center}
{\sffamily\bfseries\fontsize{21.3}{26}\selectfont Rectangular Partitions, Unit Fractions\\and Distance Multiplicities\par}
\vspace{7pt}
{\large Fedor B. Lyudogovskiy\par}

\end{center}
\noindent\textcolor{linecol}{\rule{\linewidth}{.6pt}}\par
{\small\noindent\bs{Abstract.}
For each positive distance between rectangular partitions of $n$, we count the unordered pairs of rectangles that realize it. The histogram of these multiplicities determines the multiset of prime exponents of $n$. Two pairs at the same distance have the same height ratio. We count such coincidences over $n\le X$. Without restrictions the count is $X$ times an explicit quintic in $\log X$, up to $O_\eps(X^{7/12+\eps})$. When the height ratio and the ratio of scales lie in $(1,1+\delta]$ and $(1,1+\eta]$, the normalized count has a continuous profile in $X\delta^2\eta^2$. Two explicit area factors give a uniform error bound that is sharp in order even for equal shrinking intervals. For multiplicities $2^jv$ with $v$ odd, we prove a local limit theorem with an error summable over $v$. We express the leading constants in two total variation estimates for the joint law of the exponent of two and the odd part as absolutely convergent series and prove that both are positive.\par}
\section{Introduction}\label{intro}
The six rectangles of area 12 have heights $1,2,3,4,6,12$. A move transfers one cell, leaving a partition diagram. It takes four moves to get from the rectangle of height 2 to the one of height 3, and just as many to get from height 4 to height 6. In each pair the taller rectangle is $3/2$ times as tall as the shorter one. Doubling both heights in the first pair gives the second pair.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\y/\n/\a in {0/1.97/2/6,4.5/1.97/3/4,0/0/4/3,4.5/0/6/2}{
 \foreach \i in {1,...,\a}{\foreach \j in {1,...,\n}{
 \fill[sea!88] ({\x+(\i-1-\a/2)*.198},{\y+(\j-1-\n/2)*.198}) rectangle ++(.177,.177);}}
 \node[anchor=east,font=\small] at (\x-.76,\y) {$d=\n$};}
\draw[very thick,sea] (.74,1.97)--(2.7,1.97) node[midway,above] {$3/2$};
\draw[very thick,sea] (.74,0)--(2.7,0) node[midway,above] {$3/2$};
\foreach \x in {0,4.5}{\draw[rust,very thick,dashed] (\x,.70)--(\x,1.48) node[midway,right] {$2$};}
\draw[linecol] (5.5,-.6)--(5.5,2.52);
\node[anchor=west,text width=6.9cm] at (5.96,.97){\small The two horizontal pairs have distance 4 and the two vertical pairs have distance 6. Thus the same four heights give two coincidences. The lines show which heights are paired.};
\end{tikzpicture}
\end{center}
The fifteen pairs give seven distinct distances $x$. For each of them the equation $1/x-1/y=1/12$ has an integer solution $y$. The last row counts the pairs at each distance.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}\toprule
Distance $x$&3&4&6&8&9&10&11\\
Denominator $y$&4&6&12&24&36&60&132\\
Multiplicity $M_{12}(x)$&1&2&4&3&2&2&1\\\bottomrule
\end{tabular*}
\end{center}

\subsection{Two questions about repeated distances}
Suppose that for every $r\ge1$ we know only the number $N_r$ of distances of multiplicity $r$. What can we recover about the area? By Theorem~\ref{inverse} we can recover the entire multiset of exponents in its prime factorization. The primes themselves are arbitrary. For instance, replacing 12 by 45 changes the list of distances but leaves the numbers of ones, twos, threes and fours in the last row unchanged.

\Needspace{8\baselineskip}How often do two distinct pairs realize the same distance? With no restrictions on the ratios, the count over $n\le X$ has an expansion with error $O_\eps(X^{7/12+\eps})$ (Theorem~\ref{mean}). Two distinct pairs at the same distance have the form $(sa,sb)$ and $(ta,tb)$, where $a<b$, $(a,b)=1$ and $s<t$. We also count coincidences subject to the bounds
\[
 1<b/a\le1+\delta,\qquad 1<t/s\le1+\eta.
\]
The first inequality bounds the distance by $n\delta/(1+\delta)$. The second measures how close the two realizations are in scale. Over all areas $n\le X$, let $\RR_{\delta,\eta}(X)$ count these coincidences, allowing the pairs to share a vertex. Theorem~\ref{central} shows that for $0<\delta,\eta\le1$ and $H=X\delta^2\eta^2\ge1$,
\[
 \delta\eta\,\RR_{\delta,\eta}(X)
 =c_\delta c_\eta\Psi(H)+O\big((\delta+\eta)H\log^2(2H)\big),
 \qquad c_u=\frac{\log(1+u)}u .
\]
The continuous function $\Psi$, given by the finite sum \eqref{psidef}, vanishes at $H=1$ and has order $H\log^3 H$ as $H\to\infty$. Each factor $c_u$ comes from the area of a cross section. Omitting both factors costs a power of $\log H$ as $H\to\infty$ and $\delta+\eta\to0$. With both factors, jumps at rational endpoints show that the uniform order is sharp. Counting sets of four heights introduces a second value of the same function (Theorem~\ref{unmarked}).

\subsection{Sampling a distance}
Pool the distances for $n\le X$, listing each distinct distance once per area or once per pair of rectangles. Conditional on $n=12$, the probability of drawing distance 6 is $1/7$ from the first list and $4/15$ from the second. Both models belong to the family obtained by weighting each distance by $M^\alpha$.

Section~\ref{law} studies the joint law of the exponent $J$ of two and the odd part $V$ of $M$. We compare this law first with the product of a Poisson law and the limiting law of $V$, then with the product of the actual marginals. The second comparison measures the dependence between $J$ and $V$. For fixed $\alpha$, both total variation distances are of order $(\log\log T)^{-1/2}$, where $T$ is the scale in Section~\ref{law}. Only the first leading constant depends on the type of interval (Theorem~\ref{tv}).

\subsection{Relation to earlier work}
The geometric question arose in the study of rectangular ears in the partition graph \cite{ears,support}. In Appendix~\ref{geometry} we determine the distance between their support edges in the sense of \cite[Definition 4.3]{ears}. Throughout the main text we measure distances between the rectangles themselves in the full graph.

The connection between the unit fraction equation and the divisors of a square is classical \cite{crux,oeis}. The function $\nabla^-(n,t)$ of Raouj, Stef and Tenenbaum \cite[(1.2)–(1.3)]{rst} counts the same reduced ratios in both orders, subject to a bound on the absolute logarithm. Their Theorem 1.1 gives a limit law for the normalized smallest logarithmic gap.

Ian D’Ambrosio and Nth Research Collective \cite[§1, Theorem C]{amb} open with the same pairs $(2,3)$ and $(4,6)$ at $n=12$. In their model, each distinct ratio $r>1$ contributes one point at $\tau(n^2)\log r/\log n$ for $n$ chosen uniformly from $2$ to $\lfloor X\rfloor$. Their preprint gives a Poisson limit conditional on the limiting prime sizes. Here a ratio of multiplicity $M$ contributes $\binom{M}{2}$ coincidences, and we record the scale ratio for each one.

The second moment of the multiplicities is related to the multiplicative energy of the divisor set studied by Letendre \cite{let}. The limiting law of the two logarithms at fixed thresholds follows from a general result of Sun-Kai Leung \cite{leung}. The uniform residue formula in Section~\ref{windows} also allows the intervals to vary. When $H$ stays bounded, we need the separate analysis of cross sections in Section~\ref{profile}.

For a single multiplicity, the limiting probabilities of its odd part at $\alpha=0$ are related to a theorem of Elma and Martin \cite{elma}. A general theory of signed corrections to Poisson approximation is available \cite{cdmn}. Here we need uniformity in the odd part and summable errors. A strict comparison of logarithmic derivatives ensures that both leading corrections are nonzero.

\mhead{Notation}
We write $u_+=\max(u,0)$. All logarithms are natural unless a base is specified. In sums over primes we use the letters $p,q$. For an integer $k\ge1$, let $d_k(n)$ be the coefficient of $n^{-s}$ in $\zeta(s)^k$. We write $\tau(n)$ for the number of divisors, $\omega(n)$ for the number of distinct prime divisors and $\nu_p(n)$ for the exponent of $p$. The symbols $\mu,\varphi,\gamma$ denote the Möbius function, Euler’s totient function and Euler’s constant, respectively. Put $Z=\zeta(2)$ and $W(z)=z\zeta(1+z)$, with $W(0)=1$. We use $*$ for Dirichlet convolution and $[z^j]$ for coefficient extraction. We write $[E]$ for the indicator of the condition $E$. All divisors are positive.

\section{Distances and unit fractions}\label{arith}
We identify a partition $\lambda=(\lambda_1,\lambda_2,\ldots)$ of $n$ with its Ferrers diagram in English notation, the set of cells $(i,j)\in\NN^2$ with $j\le\lambda_i$. Indices start at one, and missing rows have length zero. A diagram is a finite order ideal in the coordinatewise order. A move in the partition graph $G_n$ transfers one unit from one part to another, possibly a new part. We discard zeros and sort the parts in weakly decreasing order. We use a simple undirected graph.

\begin{lem}[Cell distance]\label{cell}
For two diagrams $U,V$ of the same area $n\ge1$,
\[
 d(U,V)=n-|U\cap V|.
\]
Let $f^S$ count the linear extensions of the order on a shape $S$. The number of shortest paths is $f^{U\setminus V}f^{V\setminus U}$, with $f^\varnothing=1$.
\end{lem}
\begin{proof}
As in \cite[Lemma 2.1]{spine}, choose the last row of a given length to lose a cell and the first row of the prescribed length to gain one. The latter length may be zero. Equal initial lengths require two distinct rows. If the donor row is longer by exactly one cell, the parts merely exchange lengths and there is no edge. In all other cases the move removes one cell and adds one cell. Conversely, if each of the two set differences consists of a single cell, these cells lie in different rows, since every row is an initial segment. The transfer is therefore legal.

A move removes at most one excess cell. To attain this lower bound, at each step remove a maximal remaining excess cell and insert a minimal missing cell. All predecessors of the latter are already present, and no successor of the former remains. Any two cells in opposite differences are incomparable because $U,V$ are order ideals. Every shortest path must remove one excess cell and supply one missing cell at each step. By incomparability, an insertion cannot obstruct a later removal, and a removal cannot obstruct a later insertion. Thus the two orders can be chosen independently. The removal order is the reverse of a linear extension and the insertion order is a linear extension. The path determines both orders.
\end{proof}

Write $\mathsf P_d=((n/d)^d)$ for the rectangular partition of height $d$, where $d\mid n$. We include the single row $\mathsf P_1$ and the single column $\mathsf P_n$. Let $\mathcal X_n$ be the set of positive distances between rectangles and let $M_n(x)$ count unordered pairs at distance $x\in\mathcal X_n$. We call two coprime positive integers in increasing order a \emph{primitive pair}.

\Needspace{5\baselineskip}\begin{thm}[Parametrization]\label{param}
The elements of $\mathcal X_n$ are in bijection both with the positive integer solutions of $1/x-1/y=1/n$ and with the coprime pairs $a<b$ satisfying $ab\mid n$. For $n=abm$ the correspondences are given by
\begin{equation}\label{xy}
 x=ma(b-a),\qquad y=mb(b-a),\qquad
 M_n(x)=\tau(m),\qquad m=(n,x,y)=(n-x,n+y).
\end{equation}
The pairs of heights realizing this distance are precisely $(ta,tb)$ with $t\mid m$. In particular,
\[
 D(n):=|\mathcal X_n|=(\tau(n^2)-1)/2.
\]
\end{thm}
\begin{proof}
For $d<e$ the intersection of $\mathsf P_d$ and $\mathsf P_e$ consists of $d$ rows of length $n/e$. Thus $x=n(1-d/e)$. Writing $d/e=a/b$ in lowest terms gives $d=ta$, $e=tb$ and $\lcm(d,e)=tab$. Hence $t$ ranges over the divisors of $m$. By the first two formulas in \eqref{xy}, the unit fractions differ by $1/n$.

Conversely, the equation implies $0<x<n$. Write $(n-x)/n=a/b$ in lowest terms. Since $x=n(b-a)/b$ and $y=n(b-a)/a$ are integers, we have $b\mid n$ and $a\mid n$, respectively, and hence $ab\mid n$. Moreover, $(x,y)=m(b-a)$ and $(ab,b-a)=1$, while $n-x=ma^2$ and $n+y=mb^2$. These identities give the two gcd formulas. Finally, $(n-x)(n+y)=n^2$, and every divisor of $n^2$ less than $n$ can serve as the first factor.
\end{proof}

This last count is \oeis{063647}. The tables \oeis{127731} and \oeis{127730} list the corresponding values of $x$ and $y$ in matching order. To add a row of multiplicities one need only compute a gcd in \eqref{xy} and count its divisors. For $t\ge0$ we also have
\[
 \nabla^-(n,t)=1+2\#\{x\in\mathcal X_n:x\le n(1-e^{-t})\}.
\]
This follows by reducing the ratio in the definition in \cite{rst}. For the same authors’ function $\nabla^+$, the numbers $ga,gb$ must satisfy $g^2ab\mid n$. Here $gab\mid n$ suffices, as the pair $4,6$ at $n=12$ already illustrates.

\subsection{Recovering the prime exponents}
Put $N_r(n)=\#\{x\in\mathcal X_n:M_n(x)=r\}$, $u(n)=2^{\omega(n)}$ and $f(n)=(u(n)-[n=1])/2$. For $q>1$ the number of factorizations $q=ab$ with $(a,b)=1$ and $a<b$ is $f(q)$. Indeed, each full prime power goes to one of the two factors. There is no such factorization for $q=1$. Thus
\begin{equation}\label{Nr}
 N_r(n)=\sum_{\substack{m\mid n\\\tau(m)=r}} f(n/m),\quad
 N_1(n)=f(n),\qquad N_2(n)=\sum_{p\mid n}f(n/p).
\end{equation}
For $n>1$ the largest multiplicity is $\tau(n)h_*/(h_*+1)$, where $h_*=\max_{p\mid n}\nu_p(n)$. Indeed, $m$ ranges over the proper divisors of $n$. The larger the exponent of a prime, the fewer divisors we lose on first dividing by that prime. For $n=1$ the list is empty.

\begin{thm}[Inverting the multiplicity histogram]\label{inverse}
Two positive integers have the same $N_r$ for every $r\ge1$ if and only if the positive exponents in their prime factorizations form the same multiset. The histogram alone suffices to reconstruct this multiset without knowing $n$.
\end{thm}
\begin{proof}
Introduce formal symbols $e_i$ for $i\ge1$ and set $e_i e_j=e_{ij}$. Multiplication of finite sums then corresponds to Dirichlet convolution. The equation $\binom{t}{2}=\sum_r rN_r$ uniquely determines the integer $t\ge1$, which equals $\tau(n)$. Count both orders of the heights and include the ratio one once, with multiplicity $t$. This gives
\begin{equation}\label{formal}
 \mathcal M=2\sum_{r\ge1}N_r e_r+e_t
 =\prod_{p^h\parallel n}\left(2\sum_{i=1}^{h} e_i+e_{h+1}\right).
\end{equation}
Indeed, for a given difference $j$ between the exponents of a prime in two divisors, there are $h+1-|j|$ choices for the two exponents. Each multiplicity from 1 to $h$ occurs for both signs of the difference, while $h+1$ occurs only once. The choices at different primes are independent. Thus the exponents determine the histogram.

If $t=1$, the histogram is empty. Otherwise let $r$ be the largest index for which $N_r>0$. Then
\[
 h_*=\frac{r}{t-r},\qquad \#\{p\mid n:\nu_p(n)=h_*\}=N_r.
\]
Indeed, the maximum of $\tau(m)$ over $m\mid n$ with $m<n$ occurs precisely at $m=n/p$ with $\nu_p(n)=h_*$. Every further division strictly decreases the divisor count, and $f(p)=1$.

We can now divide out the known factors in \eqref{formal}, one at a time. If two nonzero finite sums have largest indices $I$ and $J$, only the pair $(I,J)$ contributes to $e_{IJ}$ in their product. Its coefficient is the product of the leading coefficients. Division is therefore unique and proceeds in descending order of the indices. If the leading term of the divisor is $e_{h+1}$ and that of the product is $c e_j$, the leading term of the quotient must be $c e_{j/(h+1)}$. Multiply this term by the divisor, subtract and continue. Removing the known factors leaves a product of the same form for a smaller multiset of exponents. Its leading index is the new $t$, and halving the coefficients below this index gives the new histogram. Repeat until only $e_1$ remains.
\end{proof}

For area 12 the opening table gives $t=6$ and $(N_1,N_2,N_3,N_4)=(2,3,1,1)$. Thus
\[
 \mathcal M=4e_1+6e_2+2e_3+2e_4+e_6=(2e_1+2e_2+e_3)(2e_1+e_2).
\]
From $r=4$ we find $h_*=2$ and $N_4=1$. Dividing by $2e_1+2e_2+e_3$ leaves $2e_1+e_2$, so the other exponent is 1.

\section{Coincidences and multiplicative energy}\label{energy}
\subsection{Two reduced fractions}
A \emph{distance coincidence}, or simply a \emph{coincidence}, is an unordered pair of distinct pairs of heights realizing the same distance. Let $R(n)$ count all coincidences and $C(n)$ those in which the pairs share a vertex. Let $Q(n)$ count four-element sets of divisors $i<j<k<l$ satisfying $il=jk$.

\begin{thm}\label{code}
Coincidences are in bijection with sextuples of positive integers satisfying
\begin{equation}\label{six}
 n=ghabcd,\qquad (a,b)=(c,d)=1,\qquad a<b,\quad c<d.
\end{equation}
The two pairs of heights are $(gac,gbc)$ and $(gad,gbd)$. In particular,
\begin{equation}\label{RCQ}
 R(n)=\sum_{x\in\mathcal X_n}\binom{M_n(x)}2=(\tau*f*f)(n),\quad
 C(n)=\sum_{q^2\mid n} f(q)\tau(n/q^2),\quad R(n)=C(n)+2Q(n).
\end{equation}
\end{thm}
\begin{proof}
Take two divisors $s<t$ of $m$ in Theorem~\ref{param}. Factor out $g=(s,t)$, so that $s=gc$ and $t=gd$. Then $g\,c\,d=\lcm(s,t)\mid m$, and we take $h=m/(g\,c\,d)$. Conversely, \eqref{six} recovers both divisors. There is no coprimality condition across the two fractions. For $gh=k$ there are $\tau(k)$ ordered choices of $(g,h)$.

The pairs share a vertex precisely when $bc=ad$, that is, when the two reduced fractions agree. Then $q=ab=cd$, giving the formula for $C$. Otherwise the extreme heights are $gac,gbd$, and their product equals that of the two middle heights. Conversely, for any four heights with $il=jk$, each of the pairings $(i,j),(k,l)$ and $(i,k),(j,l)$ gives a coincidence. The third pairing cannot do so, since $l/i>k/j$.
\end{proof}

Thus $C$ is the known sequence \oeis{360012}. For $n=12$ we have $R=12$, $C=2$ and $Q=5$. We call $b/a$ the first ratio (the height ratio) and $d/c$ the second ratio (the ratio of scales). Their roles matter even when all four heights are distinct.

\subsection{Moments and the mean number of coincidences}
For real $k$ put $S_k(n)=\sum_{x\in\mathcal X_n} M_n(x)^k$ and $P_k=2S_k+\tau^k$, with powers taken pointwise. By \eqref{formal},
\[
 P_k=u*\tau^k,\qquad P_k(p^h)=(h+1)^k+2\sum_{i=1}^h i^k .
\]
For $k=2$ this counts ordered solutions of $d_1d_2=d_3d_4$ in divisors of $n$, since the equation can be written as an equality of ratios. This is the multiplicative energy $E_2$ in \cite[Theorem 1.4 and §5]{let}. This interpretation fails for $k=3$ even on a prime, where $P_3=10$ but the number of equalities between two products of three divisors is $\binom63=20$.

At a prime power, writing $v=h+1$ gives $P_2(p^h)=(2v^3+v)/3$. The local generating function is $(1-z^2)^2/(1-z)^6$. Hence $P_2=P_0*P_0$, where $P_0(n)=\tau(n^2)$ (\oeis{048691}). Each pair contributes once to $S_1=\binom{\tau}{2}$. Combining $2R=S_2-S_1$ from \eqref{RCQ} with $P_2=2S_2+\tau^2$ gives
\begin{equation}\label{rseries}
 4R=P_2-2\tau^2+\tau,\qquad
 \sum_{n\ge1}\frac{R(n)}{n^s}
 =\frac{\zeta(s)^2}{4}\left(\frac{\zeta(s)^2}{\zeta(2s)}-1\right)^2,\quad \Rea s>1.
\end{equation}
Here we used $\sum u(n)n^{-s}=\zeta(s)^2/\zeta(2s)$. For example, $P_2(12)=114$.

\begin{thm}\label{mean}
For $X\ge2$ and every $\eps>0$,
\[
 R^*(X):=\sum_{n\le X}R(n)
 =X\sum_{j=0}^5 c_j^*\log^j X+O_\eps(X^{7/12+\eps}).
\]
Put $V_2(z)=\zeta(2+2z)$. Then
\begin{align}
 c_j^*&=\frac1{4j!}[z^{5-j}]
 \frac{W(z)^6/V_2(z)^2-2z^2W(z)^4/V_2(z)+z^4W(z)^2}{1+z},\label{coef}\\
 c_5^*&=\frac1{480 Z^2},\qquad
 c_4^*=\frac{6\gamma-1-4\zeta'(2)/Z}{96Z^2}.\notag
\end{align}
\end{thm}
\begin{proof}
Write $F_R(s)$ for the full Dirichlet series in \eqref{rseries}. Fix $\eta=\min(\eps/2,1/24)$ and put $\sigma=7/12+\eta$. For $T\ge1$, Ivić’s sixth-moment estimate \cite[Corollary 2, p.~10]{ivicmean} gives
\[
 \int_1^T|\zeta(\sigma+it)|^6\dd t\ll_\sigma T .
\]
Indeed, $7/12<\sigma<1$, so $24(1-\sigma)/(17-12\sigma)<1$. We may take the positive increment in the exponent of Ivić’s error term smaller than the gap to one. The main coefficient $\sum_n d_3(n)^2 n^{-2\sigma}$ is finite. Here and below $d_k(n)\ll_{k,\nu}n^\nu$ for every $\nu>0$, since $d_k(p^h)\le k^h\le p^{h\nu}$ for large primes and $d_k(p^h)$ grows polynomially in $h$ for each remaining prime. We need no estimate at the endpoint $7/12$.

For $1\le U\le X$ choose a smooth nonincreasing weight $w$ equal to one on $(0,1]$ and zero on $[1+1/U,\infty)$ by rescaling a fixed transition. Then $w^{(j)}\ll_j U^j$. For $1/2\le\Rea s\le2$ its Mellin transform $\widehat w(s)=\int_0^\infty w(t)t^{s-1}\dd t$ satisfies
\begin{equation}\label{weight}
 |\widehat w(s)|\ll_j(1+|\Im s|)^{-1}(1+|\Im s|/U)^{-j}.
\end{equation}
Integrating by parts once gives $O(1/|s|)$. For $|\Im s|>U$, integrate by parts $j$ more times on the transition interval. Near one, $\widehat w(s)-1/s$ and each fixed-order derivative of this difference are $O(1/U)$ by integration over the same interval.

Take $U=X$. The interval $X<n<X+1$ contains at most one integer, so inserting $w(n/X)$ costs $O_\eta(X^\eta)$ by $R(n)\le\tau(n)^4$. Mellin inversion and absolute convergence give
\[
 \sum_n R(n)w(n/X)=\frac1{2\pi i}\int_{2-i\infty}^{2+i\infty} X^s F_R(s)\widehat w(s)\dd s .
\]
Shift the line to $\sigma$. On $\Rea s\ge\sigma$ the series for $1/\zeta(2s)$ and its square converge absolutely and uniformly. Thus the sole pole crossed is at one, of order six. The horizontal integrals tend to zero for fixed $X$ by \eqref{weight} with $j$ large and polynomial growth of $\zeta$ in the strip. Replacing $\widehat w(s)$ by $1/s$ in the residue costs $O((X/U)\log^5(2X))$. Substitution of $s=1+z$ in $X^sF_R(s)/s$ gives \eqref{coef}.

On the new line $|F_R(\sigma+it)|\ll_\sigma 1+|\zeta(\sigma+it)|^6$. Bounded heights contribute $O_\sigma(X^\sigma)$. For $T\ge1$ the integral over $T\le|t|\le2T$ is
\[
 \ll_{\sigma,j}\frac{X^\sigma}{T}(1+T/X)^{-j}
 \int_T^{2T}(1+|\zeta(\sigma+it)|^6)\dd t
 \ll_{\sigma,j}X^\sigma(1+T/X)^{-j}.
\]
There are $O(\log(2X))$ dyadic blocks up to $X$, and the rest form a geometric tail for $j\ge1$. This gives $O_\sigma(X^\sigma\log(2X))=O_\eps(X^{7/12+\eps})$.
\end{proof}

\begin{remark}
For comparison, a bound $\int_1^T|\zeta(1/2+it)|^6\dd t\ll_\eps T^{1+\theta+\eps}$ with $\theta\ge0$ gives the exponent $1-1/(2+2\theta)$, up to $\eps$. Indeed, for $\sum_{n\le X}d_6(n)$ we can shift to $1/2$. By \eqref{weight} the smoothing and integral errors together are $\ll_\eps X^\eps(X/U+\sqrt X U^\theta)$, balanced at $U=X^{1/(2+2\theta)}$. The fourth-moment estimate of Hardy and Littlewood, refined by Ingham \cite{ing}, gives exponent $1/2$ up to $\eps$ for $d_4$ by the same argument. The hyperbola method gives error $O(\sqrt X)$ for $d_2$. These bounds carry over to \eqref{rseries} by absolute convergence of the reciprocal factors to the right of $1/2$. To extend the main terms in the convolution, use $y|P(\log y)|\ll_{\nu,P} y^{1/2+\nu}$ for $0<y<1$, $0<\nu<1/2$ and any fixed polynomial $P$.

Interpolating the fourth moment \cite{ing} and Heath-Brown’s twelfth moment \cite[Theorem 1]{hb} with weights $3/4,1/4$ gives $\theta=1/4$, hence $3/5$. The bound of de Faveri and Pandey \cite[Theorem 1.1]{dfp} gives $\theta=7/30$, hence $22/37$. Both exponents exceed $7/12$.
\end{remark}

We also record the mean for any fixed $k\in\mathbb R$. If $b_k=2^k$ and
\[
 J_k(s)=\prod_p\left((1-p^{-s})^{b_k}\sum_{h\ge0}(h+1)^k p^{-hs}\right),
\]
then
\begin{equation}\label{genmoment}
 \sum_{n\le X}S_k(n)\sim
 \frac{J_k(1) X(\log X)^{1+b_k}}{2Z\Gamma(2+b_k)} .
\end{equation}
Indeed, the Dirichlet series for $2S_k$ is
$\zeta^{2+b_k} J_k/\zeta(2s)-\zeta^{b_k} J_k$. The linear terms in the Euler factors of $J_k$ cancel. For $\sigma=\Rea s\ge2/3$ the remaining terms of positive degree have absolute sum $O_k(p^{-2\sigma})$ by polynomial growth in $h$ and the expansion of $(1-p^{-s})^{b_k}$. The product therefore converges normally in a neighborhood of $\Rea s\ge3/4$, and $J_k(1)>0$ since every factor at one is positive. The lemma in Appendix~\ref{sd} applies to both series, with the majorant verified in Section~\ref{maj}. For integer $k\ge1$, replacing $M^k$ by $\binom{M}{k}$ divides the main term by $k!$, since all lower moments have smaller order.

\Needspace{10\baselineskip}\section{Restrictions on the two ratios}\label{windows}
\subsection{Two measures on products}
For intervals $I,J\subseteq(1,\infty)$, let $\RR_{I,J}(X)$ count the sextuples in \eqref{six} with $n\le X$, $b/a\in I$ and $d/c\in J$. We use two families of intervals distinguished by their position relative to one.
\[
 F_Y=(Y,\infty),\quad Y\ge1,\qquad
 \mathcal N_\delta=(1,1+\delta],\quad 0<\delta\le1 .
\]
We call the first family \emph{far intervals} and the second \emph{near intervals}. Write $\RR_{\delta,\eta}=\RR_{\mathcal N_\delta,\mathcal N_\eta}$. Define the measure $\nu_I$ and its cumulative mass by
\begin{equation}\label{measure}
 \nu_I=\lambda_I\!\!\!\sum_{\substack{a<b,\ (a,b)=1\\ b/a\in I}}\!\!\!\delta_{ab/S_I},
 \qquad K_I(y)=\nu_I([1,y]).
\end{equation}
Here $\delta_z$ denotes the unit point mass at $z$. We choose the parameters in the table so that the estimates hold uniformly for all admissible $Y,\delta$. Recall that $c_\delta=\log(1+\delta)/\delta$.
\begin{center}
\begin{tabular*}{.78\linewidth}{@{\extracolsep{\fill}}lcccc@{}}\toprule
$I$ &$S_I$&$\lambda_I$&$\rho_I$&$\kappa_I$\\\midrule
$F_Y$&$Y$&$1/Y$&2&$1/(2Z)$\\
$\mathcal N_\delta$&$\delta^{-2}$&$\delta$&1&$c_\delta/(2Z)$\\\bottomrule
\end{tabular*}
\end{center}
In the first case $ab>Y$, and in the second $a\ge1/\delta$. Thus both measures are supported strictly to the right of 1. We set $K_I(y)=0$ for $y<1$.

\begin{lem}\label{mass}
Uniformly for $y\ge1$ and for all intervals in either family,
\begin{align}
 K_I(y)&=yP_I(\log y)+O(\sqrt y\log(2y)),\label{single}\\
 P_{F_Y}(t)&=\frac{t}{2Z}+\frac{\gamma-1/2}{Z}-\frac{\zeta'(2)}{Z^2},
 &P_{\mathcal N_\delta}(t)&=\frac{c_\delta}{2Z}.\notag
\end{align}
\end{lem}
\begin{proof}
First drop the coprimality condition. For $F_Y$ we obtain
\[
 \frac1Y\sum_{a\le\sqrt y}\big(\floor{Yy/a}-\floor{Ya}\big)
 =\tfrac12 y\log y+(\gamma-\tfrac12)y+O(\sqrt y)
\]
by the asymptotic formula for the harmonic sum. Subtracting the second floor excludes the lower endpoint even when $Ya$ is an integer.

For $\mathcal N_\delta$ put $i=b-a$ and $z=\delta a$. Then $i\le z$ and $z(z+\delta i)\le y$. For fixed $u=i$ the interval of admissible values of $z$ has length
\begin{equation}\label{length}
 L_d(u)=\left(\sqrt{y+d^2u^2/4}-(1+d/2)u\right)_+,
 \qquad d=\delta,\quad u_d=\sqrt{y/(1+d)}.
\end{equation}
The interval is empty for $u>u_d$. Since the length is decreasing, its sum over $i\ge1$ differs from its integral by at most $\sqrt y$. After multiplication by $\delta$, rounding the endpoints contributes $O(\delta\sqrt y)$. For fixed $0<z\le\sqrt y$ the admissible values of $u$ satisfy
$0\le u\le\min\{z,(y/z-z)/d\}$. The upper bounds agree at $z=u_d$. Integrating first with respect to $u$ gives
\begin{equation}\label{area}
 \int_0^\infty L_d(u)\dd u
 =\frac{u_d^2}{2}+\frac1d\int_{u_d}^{\sqrt y}(y/z-z)\dd z
 =\frac{yc_d}{2}.
\end{equation}

Factoring out a common divisor $l$ replaces $y$ by $y/l^2$ and preserves the ratio. Möbius inversion thus amounts to summing each unrestricted count with weights $\mu(l)$ over $l\le\sqrt y$. The rounding errors contribute $O(\sqrt y\log(2y))$. Extending the main terms to infinity costs $O(\sqrt y)$, since
$\sum_{l>\sqrt y}l^{-2}(1+\log(l/\sqrt y))\ll y^{-1/2}$.
Now use $\sum_l\mu(l)l^{-2}=1/Z$ and $\sum_l\mu(l)l^{-2}\log l=\zeta'(2)/Z^2$.
\end{proof}

\subsection{A uniform residue formula}
Put $A_I(s)=\int_{[1,\infty)}y^{-s}\dd\nu_I(y)$ for $\Rea s>1$. Integration by parts gives the continuation
\begin{equation}\label{AI}
 A_I(s)=s\sum_{j=0}^{\rho_I-1}\frac{P_I^{(j)}(0)}{(s-1)^{j+1}}
 +s\int_1^\infty\frac{K_I(y)-yP_I(\log y)}{y^{s+1}}\dd y .
\end{equation}
The integral is analytic for $\Rea s>1/2$. On $|s-1|\le1/4$ it and any fixed number of its derivatives are bounded uniformly in $I$. The pole has order $\rho_I$ and leading coefficient $\kappa_I$.

\begin{thm}[Four combinations of intervals]\label{residue}
Choose $I,J$ independently from the two families above and put $T=X/(S_I S_J)$. For $T<1$ there are no coincidences. For $T\ge1$ and every $\eps>0$ we have, uniformly in both intervals,
\begin{equation}\label{allwindows}
 \lambda_I\lambda_J\RR_{I,J}(X)=
 \Res_{s=1}\frac{T^s} s\zeta(s)^2 A_I(s) A_J(s)
 +O_\eps(T^{5/6+\eps}).
\end{equation}
The residue is $T$ times a polynomial in $\log T$ of degree $r=1+\rho_I+\rho_J$ with leading coefficient $\kappa_I\kappa_J/r!$. All coefficients of the polynomial are bounded by an absolute constant.
\end{thm}
\begin{proof}
Both measures are supported strictly above one, so even at $T=1$ the count is zero. Grouping by $k=gh$ gives
\begin{equation}\label{conv}
 \lambda_I\lambda_J\RR_{I,J}(X)
 =\sum_{k\le T}\tau(k)\int_{xy\le T/k}\dd\nu_I(x)\dd\nu_J(y).
\end{equation}
The cumulative mass of each of the three measures, including $\sum_k\tau(k)\delta_k$, has an error of $O_\eps(y^{1/2+\eps})$. For the last measure the Dirichlet hyperbola method gives
$\sum_{k\le y}\tau(k)=y(\log y+2\gamma-1)+O(\sqrt y)$
by summing first over each factor up to $\sqrt y$ and subtracting the square $\floor{\sqrt y}^2$.

Apply Lemma~\ref{convolution} of Appendix~\ref{convapp} to $\nu_I,\nu_J$ with both cutoffs equal to $\sqrt T$. The error is $O_\eps(T^{3/4+\eps})$. By \eqref{AI} the main term, the residue of $T^sA_I(s)A_J(s)/s$ at one, is $T$ times a polynomial in $\log T$ of degree $\rho_I+\rho_J-1\le3$ with uniformly bounded coefficients. The multiplicative convolution is positive and locally finite, since $xy\le T$ restricts both variables to $[1,T]$. Thus we can apply the lemma again, now with $b_1=3/4$ for this convolution and $b_2=1/2$ for the divisor measure. Taking $U=T^{2/3}$ and $V=T^{1/3}$ gives $UV^{1/2}=U^{3/4}V=T^{5/6}$. Multiplying the three transforms gives \eqref{allwindows} and the stated coefficients.
\end{proof}

\begin{center}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lccc@{}}\toprule
$(I,J)$& $T$&Weight on the left of \eqref{allwindows}& $r$\\\midrule
$(F_Y,F_{Y'})$ & $X/(YY')$&$1/(YY')$&5\\
$(F_Y,\mathcal N_\eta)$ & $X\eta^2/Y$&$\eta/Y$&4\\
$(\mathcal N_\delta,F_Y)$ & $X\delta^2/Y$&$\delta/Y$&4\\
$(\mathcal N_\delta,\mathcal N_\eta)$ & $X\delta^2\eta^2$&$\delta\eta$&3\\\bottomrule
\end{tabular*}
\end{center}
As $H=X\delta^2\eta^2\to\infty$, we have uniformly
\begin{equation}\label{largeH}
 \RR_{\delta,\eta}(X)\sim
 \frac{X\log(1+\delta)\log(1+\eta)}{24Z^2}\log^3 H,
\end{equation}
since $\log 2\le c_\delta,c_\eta\le1$. For bounded $H$, formula \eqref{allwindows} alone does not give a vanishing error.

\subsection{The logarithms of the ratios and the Dirichlet law}
Let $X\ge4$. Choose a coincidence uniformly from all those with $n\le X$. Uniformly for $u,v\ge0$ as $X\to\infty$,
\begin{equation}\label{weak}
 \PP\big(b/a>X^u,\ d/c>X^v\big)=(1-u-v)_+^5+O(1/\log X).
\end{equation}
The event is impossible for $u+v\ge1$. Otherwise divide \eqref{allwindows} for two far intervals by the formula in Theorem~\ref{mean}, using $\log T=(1-u-v)\log X$ and fixing $0<\eps<1/6$. After we restore the factor $X^{u+v}$, the remainder contributes $O(XT^{-1/6+\eps})=O(X)$, and the lower powers of $\log T$ contribute $O(X(1+\log^4 X))$ uniformly down to $T=1$.

The weak limit itself follows from \cite[Definitions 7.2–7.3, Corollary 7.1]{leung}. Drop both ordering conditions in \eqref{six} and assign the weight $G=[(a,b)=1][(c,d)=1]$ to each sextuple with a given product. The sum of the weights is $(\tau*u*u)(n)=P_2(n)$ by the local generating functions. In Leung’s notation take $f_{\rm L}=P_2$. Since the sum of the weights is positive, the normalized multivariate function is just $G$. Both functions are multiplicative, $P_2\le d_6$, $P_2(p)=6$, and $G=1$ whenever at most one argument differs from one. Thus all the series measuring deviations at primes vanish identically. The parameters are $6$ and $(1,1,1,1,1,1)$, giving the uniform law on the five-dimensional simplex.

By \eqref{rseries} we have $\sum_{n\le X}P_2(n)\ge4R^*(X)$. The bound $\sum_{n\le y}d_6(n)\le y(1+\log y)^5$ shows that the mass of $n\le X^{1-\eps}$ is negligible (at $n=1$ take all logarithmic proportions to be zero). We may therefore replace $\log n$ by $\log X$ in the normalization. The hyperplanes of equality have measure zero, and by symmetry the two required orderings hold simultaneously with probability $1/4$. Subtracting $u$ and $v$ from the larger coordinates of the respective pairs maps the restricted region onto the same ordered portion of the simplex with coordinate sum $1-u-v$. The ratio of the five-dimensional volumes gives the main term in \eqref{weak}.

\section{Two ratios near one and the critical profile}\label{profile}
For a height ratio in $\mathcal N_\delta$, the difference $i=b-a\ge1$ forces $a\ge i/\delta$. Thus the natural scale for $ab$ is $\delta^{-2}$. The second fraction contributes another factor of the same kind. If the widths shrink fast enough, the number of possible differences and products $gh$ stays bounded even for arbitrarily large $X$. We retain these discrete variables and integrate only over the smaller member of each pair.

Let $w_i=\varphi(i)/i$, $H=X\delta^2\eta^2$ and $B_k=\sqrt{H/k}$. Define
\begin{equation}\label{psidef}
 \Psi(H)=\sum_{k\le H}\tau(k)\sum_{ij\le B_k}w_iw_j
 \left(B_k\log\frac{B_k}{ij}-B_k+ij\right).
\end{equation}
Empty sums are zero. Each term vanishes as it enters the sum at $B_k=ij$, so $\Psi$ is continuous. On $1\le H\le2$ it equals $\sqrt H\log\sqrt H-\sqrt H+1$.

\begin{thm}[Critical profile]\label{central}
For all $0<\delta,\eta\le1$ and $H\ge1$,
\begin{equation}\label{critical}
 \boxed{\ \delta\eta\,\RR_{\delta,\eta}(X)
 =c_\delta c_\eta\Psi(H)+O\big((\delta+\eta)H\log^2(2H)\big).\ }
\end{equation}
The implied constant is absolute. In particular, as $\delta,\eta\to0$ with $H$ fixed, the left-hand side tends to $\Psi(H)$. The widths need not be comparable.
\end{thm}

\subsection{The area correction for a single cross section}
Abbreviate $K_{\mathcal N_d}$ to $K_d$. Define $\nu_\infty$ as the sum over $i\ge1$ of the pushforwards of the measures $w_i\dd z$ on $[i,\infty)$ under $z\mapsto z^2$. Its cumulative mass is
\[
 K_\infty(y)=\sum_{i\ge1} w_i(\sqrt y-i)_+ .
\]
This measure is locally finite, with $K_\infty(y)\ll y$.

\begin{lem}\label{centering}
For $y\ge1$ and $0<d\le1$ we have
\begin{equation}\label{singleerror}
 |K_d(y)-c_d K_\infty(y)|\ll d\sqrt y\log(2y).
\end{equation}
\end{lem}
\begin{proof}
In \eqref{length} with $u=i$ we must count only those $a$ for which $(a,i)=1$. For $i\le u_d$ the number of points with $l\mid a$ is
\[
 \left\lfloor\frac{\sqrt{y+d^2i^2/4}-di/2}{dl}\right\rfloor
 -\left\lceil\frac{i}{dl}\right\rceil+1
 =\frac{L_d(i)}{dl}+O(1).
\]
Both endpoints are included. When they coincide, the count can be either zero or one. An empty section contributes zero. Sum with weights $\mu(l)$ over $l\mid i$ and multiply by $d$. Since $\sum_{l\mid i}\mu(l)/l=w_i$, this gives
\[
 K_d(y)=\sum_i w_iL_d(i)+O\left(d\sum_{i\le\sqrt y}\tau(i)\right)
       =\sum_i w_iL_d(i)+O(d\sqrt y\log(2y)).
\]

Put $L_0(u)=(\sqrt y-u)_+$ and $D(u)=L_d(u)-c_dL_0(u)$. By \eqref{area} the integral of $D$ over the positive half-line vanishes. On $(0,u_d)$ the derivative of $L_d-L_0$ is
\[
 \frac{d^2u}{4\sqrt{y+d^2u^2/4}}-d/2\ \in[-d/2,0].
\]
It equals one on $(u_d,\sqrt y)$ and zero on $(\sqrt y,\infty)$. Both functions are continuous and their difference starts at zero. Hence
\[
 \Var(L_d-L_0)=2(\sqrt y-u_d)\le d\sqrt y,\qquad
 \Var D\le\tfrac32 d\sqrt y .
\]
In the last bound we used $1-c_d=\int_0^1\frac{d\,u}{1+d\,u}\dd u\le d/2$.

Finally,
\[
 \sum_{i\le u}w_i=\sum_{l\le u}\frac{\mu(l)}l\floor{u/l}
 =u/Z+O(\log(2+u)).
\]
Integrating $D$ by parts against this cumulative sum eliminates the linear term. The remainder in the cumulative sum vanishes at zero, and $D$ itself vanishes at the right endpoint. Hence $\sum_i w_iD(i)\ll\Var D\log(2y)$, proving \eqref{singleerror}.
\end{proof}

\subsection{Replacing the measures one at a time}
\begin{proof}[Proof of Theorem~\ref{central}]
Let $\nu$ be either of the measures $\nu_{\mathcal N_d},\nu_\infty$. Both are positive and satisfy $\nu([1,y])\ll y$ uniformly in $d$. For $Y\ge1$,
\[
 \int_{[1,Y]}x^{-1/2}\log(2Y/x)\dd\nu(x)\ll\sqrt Y,
\]
since the contribution of $Y/2^{j+1}<x\le Y/2^j$ is at most a constant times $\sqrt Y(j+1)2^{-j/2}$.

Set $Y=H/k$ in \eqref{conv}. First replace $\nu_{\mathcal N_\delta}$ by $c_\delta\nu_\infty$. Applying \eqref{singleerror} at $Y/x$ and integrating against the other measure gives an error of $O(\delta Y)$. Replacing the second measure by $c_\eta\nu_\infty$ then costs $O(\eta Y)$, since $c_\delta\le1$. Only the measure left unchanged at each step needs to be positive. The total error has the required order because
$\sum_{k\le H}\tau(k)/k\le(1+\log H)^2$.

With both limiting measures in place, it remains, for $ij\le B_k$, to find the area of the region $z\ge i$, $z'\ge j$, $zz'\le B_k$. It is
\[
 \int_i^{B_k/j}(B_k/z-j)\dd z=B_k\log(B_k/(ij))-B_k+ij .
\]
This gives exactly \eqref{psidef}.
\end{proof}

\Needspace{13\baselineskip}\mhead{An example at fixed scale}
Take $\delta=\eta=1/t$ with $t\ge1$ an integer and $X=4t^4$. The bound $b/a\le1+1/t$ forces $a\ge t(b-a)$. If $b-a\ge2$, then $ab\ge4t(t+1)$, while $cd>t^2$, contradicting $abcd\le X$. By symmetry both differences must equal one. For the exact count it suffices to sum $\tau(k)$ over $k\,a(a+1)c(c+1)\le4t^4$ with $a,c\ge t$. The profile gives $\Psi(4)=0.560910947\ldots$.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}\toprule
$t$&4&16&64&1024\\\midrule
$\RR_{1/t,1/t}(4t^4)$&8&147&2301&588140\\
$t^{-2}\RR_{1/t,1/t}(4t^4)$&0.500000&0.574219&0.561768&0.560894\\\bottomrule
\end{tabular*}
\end{center}
For fixed $H$, the estimate \eqref{critical} makes no claim that the correction improves the approximation for every individual $t$. Its necessity becomes apparent as $H$ grows.

\subsection{Asymptotics of the profile}
\begin{thm}\label{strong}
There is an absolute constant $c>0$ such that, for $H\ge e^e$ and $L=\log H$,
\begin{align}
 \Psi(H)&=H\mathcal P_3(L)
 +O\left(\sqrt H\exp\{-cL^{3/5}(\log L)^{-1/5}\}\right),\label{profileexp}\\
 \mathcal P_3(L)&=[z^3]\frac{e^{Lz}W(z)^2W(2z)^2}
 {4(1+z)(1+2z)^2\zeta(2+2z)^2}.\label{profilepoly}
\end{align}
The leading coefficient is $1/(24Z^2)$.
\end{thm}
We give the proof in Appendix~\ref{mellin}. The remainder in \eqref{profileexp} concerns the continuous profile itself. The error in \eqref{critical} arises in passing from lattice points to continuous cross sections.

\begin{cor}\phantomsection\label{uncorrected}
As $H\to\infty$ and $\delta+\eta\to0$ simultaneously,
\[
 \delta\eta\,\RR_{\delta,\eta}(X)-\Psi(H)
 \sim-\frac{(\delta+\eta)H\log^3 H}{48Z^2}.
\]
\end{cor}
\begin{proof}
Subtract $\Psi(H)$ from \eqref{critical}. Use $c_\delta c_\eta=1-(\delta+\eta)/2+O((\delta+\eta)^2)$ and insert the leading term of Theorem~\ref{strong}. The ratio of the error in \eqref{critical} to the absolute value of the displayed main term is $O(1/\log H)$.
\end{proof}
For instance, $\delta=\eta=1/t$ and $X=t^5$ give $H=t$. Omitting both factors precludes a general error bound of order $(\delta+\eta)H\log^2(2H)$.

\begin{prop}[Sharpness of the uniform error bound]\phantomsection\label{sharp}
For $0<d\le1$ put $H=Xd^4$ and $E_X(d)=d^2\RR_{d,d}(X)-c_d^2\Psi(H)$. There are widths $d_t\sim1/t$ for integers $t\to\infty$ such that, with $X_t=t^5$ and $H_t=X_td_t^4\sim t$,
\[
 \liminf_{t\to\infty}\frac{|E_{X_t}(d_t)|}{d_t H_t\log^2 H_t}\ge\frac1{4Z}.
\]
Thus even for equal shrinking intervals the error in \eqref{critical} cannot be replaced uniformly by $o(dH\log^2 H)$ as $H\to\infty$.
\end{prop}
\begin{proof}
Fix $X>0$ and increase both widths together. At $d=1/t$ for an integer $t\ge2$, the only primitive pair entering either interval is $(t,t+1)$. For fixed $X$ only finitely many sextuples occur, so the left limit excludes precisely those with at least one ratio at the endpoint. The factor $d^2$ is continuous.

Put $Y=Xd^2/[t(t+1)]=H/(1+d)$. With the first pair fixed at the endpoint and the second allowed to include it, the contribution is
\[
 A=d\sum_{k\le Y}\tau(k)K_d(Y/k).
\]
The mass $K_d$ already includes one factor of $d$. For $Y\ge2$,
\[
 A=d\left(\frac{c_d}{4Z}Y\log^2Y+O(Y\log(2Y))\right).
\]
Indeed, apply Lemma~\ref{convolution} to $\nu_{\mathcal N_d}$ and the divisor measure with both cutoffs equal to $\sqrt Y$. The pole has order three, giving leading coefficient $\kappa_{\mathcal N_d}/2=c_d/(4Z)$. The lower coefficients are uniformly bounded, and $O_\eps(Y^{3/4+\eps})$ is absorbed for any fixed $0<\eps<1/4$.

Fixing the second pair contributes the same $A$. With both pairs fixed we must have $k\le X/[t(t+1)]^2=H/(1+d)^2$. Since the profile term is continuous, the full jump is
\[
 E_X(d)-E_X(d-)=2A-d^2\!\!\sum_{k\le H/(1+d)^2}\tau(k).
\]
For $H\ge1$ the overlap is $O(d^2H\log(2H))$. Now take $X=t^5$. At the endpoint $H=t$, so $Y\sim H$, $c_d\to1$ and the jump is $(1/(2Z)+o(1))dH\log^2H$.

At least one of $|E_X(d)|$ and $|E_X(d-)|$ is at least half the jump. At fixed $X$ the denominator $dH\log^2H$ is continuous and positive near the endpoint for $H>1$. If the endpoint gives the larger value, take $d_t=d$. Otherwise choose $d_t\in(d-t^{-2},d)$ so close to $d$ that $X d_t^4>1$ and the normalized absolute error differs from its left limit by less than $1/t$. Then $td_t\to1$, which proves the assertion.
\end{proof}

\subsection{Sets of four distinct vertices}
In the opening example, with $\delta=1$ and $\eta=1/2$, a first ratio of 2 and a second ratio of $3/2$ are admissible. Interchanging them violates the second restriction. Thus simply dividing by two can give the wrong count of sets of heights.

Write $D_{\delta,\eta}(X)$ for the number of sextuples with a shared vertex and $B_{\delta,\eta}(X)=\RR_{\delta,\eta}(X)-D_{\delta,\eta}(X)$ for the number with four distinct vertices. The latter counts each admissible pairing separately. We call such a choice a \emph{marked pairing}. Let $\UN_{\delta,\eta}(X)$ count sets of four heights admitting at least one such pairing. As before, we count the same set separately at different areas.

\begin{thm}\label{unmarked}
Put $m=\min(\delta,\eta)$ and $H'=Xm^4$. Then we have the exact identity
\begin{equation}\label{unmarkedid}
 \UN_{\delta,\eta}=B_{\delta,\eta}-\tfrac12 B_{m,m}.
\end{equation}
For $H\ge1$ the count $B_{\delta,\eta}$ satisfies \eqref{critical} with the same error bound, and
\[
 \delta\eta\,\UN_{\delta,\eta}(X)=c_\delta c_\eta\Psi(H)
 -\frac{\delta\eta}{2m^2}c_m^2\Psi(H')+O\big((\delta+\eta)H\log^2(2H)\big).
\]
\end{thm}
\begin{proof}
In a diagonal sextuple the two primitive pairs coincide. There are no such sextuples if $H'<1$. Otherwise the condition $k(ab)^2\le X$ gives
\[
 D_{\delta,\eta}(X)=\frac1m\sum_{k\le H'}\tau(k) K_m(\sqrt{H'/k})
 \ll \frac{H'}m\log(2H'),
\]
since $K_m(y)\ll y$ and $\sum_{k\le t}\tau(k)/\sqrt k\ll\sqrt t\log(2t)$. Thus $\delta\eta D_{\delta,\eta}\ll mH\log(2H)$ by $m^2\le\delta\eta$.

For four heights $i<j<k<l$ with $il=jk$, the two pairings give the ratios $j/i,k/i$ in one order or the other. Both orders are admissible exactly when both ratios lie in $\mathcal N_m$. In that case $B_{m,m}$ counts the set twice. Inclusion–exclusion gives \eqref{unmarkedid}. Apply \eqref{critical} to both terms, using $\delta\eta H'/m\le mH$ and $H'\le H$. If $H'<1$, the second term is identically zero.
\end{proof}

\Needspace{15\baselineskip}\subsection{The first two areas}
The two thresholds below are the two smallest \emph{distinct} areas admitting a sextuple of the specified type. By symmetry we may assume $\delta\ge\eta$. Put
\[
 t=\lceil1/\delta\rceil,\quad u=\lceil1/\eta\rceil,\quad p_j=j(j+1),\qquad
 q_\delta=\begin{cases}15,&t=2,\ \delta\ge2/3,\\p_{t+2},&\text{otherwise}.\end{cases}
\]
\begin{thm}\label{threshold}
The following table gives the thresholds for all $0<\eta\le\delta\le1$.
\begin{center}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
Condition & First threshold & Second threshold\\\midrule
All coincidences &$p_tp_u$&$p_t\min(2p_u,p_{u+1})$\\
Four vertices, $t<u$ &$p_tp_u$&$p_t\min(2p_u,p_{u+1})$\\
Four vertices, $t=u$ &$p_tp_{t+1}$&$p_t\min(2p_{t+1},q_\delta)$\\\bottomrule
\end{tabular*}
\end{center}
\end{thm}
\begin{proof}
The three smallest products of primitive pairs in the first interval are $p_t,p_{t+1},q_\delta$. Indeed, a difference of one gives the successive products $p_j$ starting at $j=t$. A difference of at least two forces $a\ge2t-1$. For $t\ge3$ we already have $(2t-1)(2t+1)>(t+2)(t+3)$. For $t=2$ the only additional pair that can give a product below 20 is $(3,5)$, which gives 15 and is admissible exactly when $\delta\ge2/3$. For $t=1$ a difference of two requires odd $a\ge3$, and a difference of at least three gives a product of at least 18. In particular, the first two pairs are unique.

With the diagonal allowed, the first choice gives $p_tp_u$. The smallest increase in $gh$ doubles the area. Moving to the next pair in the second interval costs no more than doing so in the first, since $p_{j+1}/p_j=1+2/j$ decreases. When $t<u$, both doubling and replacing $p_u$ by $p_{u+1}$ keep the fractions distinct. When $t=u$, the two intervals have the same first and second pairs. Four distinct vertices require us to start with these two pairs. The third product in the narrower interval is at least $q_\delta$ by inclusion. The next area comes either from doubling or from combining the first pair with the third pair in the wider interval. Using the second pair twice would give equal fractions, while using the third without the first would give a larger product. A tie between the two candidates for the second threshold does not affect the answer.
\end{proof}
For example, with $\delta=2/3$ and $\eta=1/2$ the first two areas for four vertices are 72 and 90. Decreasing $\delta$ to $3/5$ raises the second threshold to 120.

\section{A local limit theorem for multiplicities}\label{law}
\subsection{The two factors of a multiplicity}
Fix an interval $I$ from Section~\ref{windows}. Form a list with one entry for each $(n,x)$ with $n\le X$, $x\in\mathcal X_n$ and $n/(n-x)\in I$. By Theorem~\ref{param}, specifying an entry amounts to choosing a primitive pair $a_1<b_1$ with $b_1/a_1\in I$ and a positive integer $m$ with $a_1b_1m\le X$. Indeed, $n/(n-x)=b_1/a_1$. Write the multiplicity of this entry $M=\tau(m)$ as
\[
 M=2^J V,\qquad J=J(m)=\nu_2(\tau(m)),\qquad V=V(m)=\tau(m)_{\odd}.
\]
The subscript $\odd$ denotes the odd part. Let $B_I(j,v;X)$ count entries with $J=j$ and $V=v$. Throughout this section $j\ge0$ is an integer and $v\ge1$ is odd. We now use the scale of a single interval,
\[
 T=X/S_I,\qquad L=\log T,\qquad \ell=\log L,\qquad
 \rho=\rho_I,\quad \kappa=\kappa_I,\quad \lambda=\lambda_I.
\]
All limits in this section are taken as $T\to\infty$.

For fixed $v$ introduce a variable $w_q$ for each prime $q\mid v$. For odd $u$ put $\chi(u)=\prod_{q\mid v}w_q^{\nu_q(u)}$ if every prime divisor of $u$ divides $v$, and $\chi(u)=0$ otherwise. In particular, $\chi(1)=1$. The operator $[v]$ extracts the coefficient of $\prod_{q\mid v}w_q^{\nu_q(v)}$. There are no variables when $v=1$. We adopt the convention $0^0=1$. Define
\begin{align}
 G(s,z,\mathbf w)&=\prod_p\left((1-p^{-s})^z
 \sum_{h\ge0}\frac{z^{\nu_2(h+1)}\chi((h+1)_{\odd})}{p^{hs}}\right),\label{localproduct}\\
 G_v(z)&=[v]G(1,z,\mathbf w),\qquad A_{\rho,v}(z)=\frac{G_v(z)}{\Gamma(\rho+z)}.\label{aV}
\end{align}
In \eqref{localproduct} we use the power series for the logarithm of $1-p^{-s}$.

\begin{thm}[Local limit theorem]\label{local}
For any fixed $K,B>0$, uniformly over both families of intervals, all odd $v\ge1$ and all integers $0\le j\le K\ell$,
\begin{equation}\label{localformula}
 B_I(j,v;X)=\frac{\kappa T}{\lambda}L^{\rho-1}\frac{\ell^j}{j!}
 \left(A_{\rho,v}(j/\ell)+O_{K,B}(v^{-B}/\ell)\right).
\end{equation}
The error inside the parentheses is absolute. We prove a relative estimate over a growing range below. For each $v$ the function $A_{\rho,v}$ is entire and strictly positive on the real half-line $z\ge0$.
\end{thm}

A prime occurring to the first power contributes a factor of two to $\tau(m)$. Thus every prime can contribute to $J$, whereas nontrivial odd factors arise only from prime powers $p^h$ with $h\ge2$. This distinction accounts for the arbitrary fixed power of decay in $v$ in the error term of \eqref{localformula}.

\subsection{Uniform majorants}\label{maj}
Put $b_z(m)=z^{J(m)}\chi(V(m))$. For $|z|\le K+2$ and $|w_q|\le q^B$, writing $r=|z|$, we have
\[
 |b_z(m)|\le a_r(m):=r^{J(m)}V(m)^B,\qquad
 a_r(p^h)\le(h+1)^{B+\log_2(K+2)} .
\]
Here $\log_2$ denotes the logarithm to base two. The local bound is independent of the number of variables. For every integer $D\ge0$,
\begin{equation}\label{major}
 (h+1)^D\le d_{2^D}(p^h).
\end{equation}
Indeed, given a list of $D$ integers between zero and $h$, record at each level $1\le i\le h$ the set of indices whose entries are at least $i$. The frequencies of the $2^D$ possible sets form a weak composition of $h$ and determine the list uniquely. Each entry is the sum of the frequencies of the sets containing its index. Hence a fixed divisor function majorizes $a_r$. Convolution with $d_\rho$ increases its index by $\rho$. The same argument supplies majorants for $\tau^k$ and $P_k$ in the proof of \eqref{genmoment}, since $u\le d_2$.

The Dirichlet series of $b_z$ for $\Rea s>1$ is $\zeta(s)^zG(s,z,\mathbf w)$. In each factor of \eqref{localproduct} the term $z p^{-s}$ cancels. For $\sigma=\Rea s\ge3/4$ the sum of the absolute values of the terms of degree at least two is at most $C_{K,B}p^{-2\sigma}$. This follows from the polynomial majorant and the uniform expansion of $(1-u)^z$ for $|u|\le2^{-3/4}$. Thus the product converges normally and is uniformly bounded. The same argument, with the expansion taken on a slightly larger disk, works down to real part two thirds. This gives holomorphy in the neighborhood used in Appendix~\ref{sd}. The same conclusions hold for $a_r$ with exponent $r$ in place of $z$ and weight $u^B$ for every odd $u$. Individual Euler factors may vanish.

Applying the estimates with $B+1$ gives holomorphy in the marking variables on a neighborhood of the original closed polydisk. On the circles $|w_q|=q^B$ we use the bounds for $B$. In Cauchy’s formula the product of the normalized angular measures has mass one in every dimension, and the radii supply exactly $\prod_{q\mid v}q^{-B\nu_q(v)}=v^{-B}$. In particular, on every fixed disk in $z$,
\begin{equation}\label{cauchy}
 |G_v^{(k)}(z)|+|A_{\rho,v}^{(k)}(z)|\ll_{K,B,k}v^{-B},\qquad |z|\le K ,
\end{equation}
for each fixed $k$. For $z\ge0$ all local coefficients in the marking variables are nonnegative. For $v>1$ take $h=v-1$ at one prime and retain the terms $h=0,1$ at all other primes. The infinite product of the corresponding factors $(1-1/p)^z(1+z/p)$ is positive, since these factors are $1+O_z(p^{-2})$. For $v=1$ retain the latter choices at every prime. This proves positivity even at $z=0$.

\subsection{Summing over the interval}
Apply Lemma~\ref{selberg} of Appendix~\ref{sd} to $a_r$ with $N=0$. For the second estimate below, evaluate the Dirichlet series with nonnegative coefficients at $1+1/\log(2y)$. We obtain, respectively,
\begin{equation}\label{ar}
 \sum_{m\le y} a_r(m)\ll y\log^{r-1}(2y),\qquad
 \sum_{m\le y}\frac{a_r(m)}m\ll \log^r(2y),\qquad y\ge1 .
\end{equation}
At $r=0$ the first estimate uses the zero of the reciprocal gamma function at the origin. For bounded $y\ge1$ the divisor majorant suffices. Evaluating the series in the second estimate avoids the loss of uniformity as $r\downarrow0$ that would result from partial summation.

\begin{lem}\label{generator}
For each fixed $B>0$, on every fixed disk $|z|\le K$, uniformly in $I$ and $v$,
\begin{equation}\label{generatorform}
 \frac{\lambda}{\kappa T L^{\rho-1}}
 \sum_{j\ge0}B_I(j,v;X)z^j
 = e^{\ell z}A_{\rho,v}(z)+O_{K,B}(v^{-B}L^{|z|-1}).
\end{equation}
\end{lem}
\begin{proof}
Before extracting $[v]$, the weighted sum over entries is
\[\lambda^{-1}\sum_{m\le T}b_z(m)K_I(T/m).\]
Replace $K_I(y)$ by $\kappa\sum_{d\le y}d_\rho(d)$. For $\rho=2$ the error in this replacement is $O(y)$ by \eqref{single}. Before division by $\lambda$, its total contribution is $O(TL^r)$ by \eqref{ar}. For $\rho=1$ the error is $O(\sqrt y\log(2y))$ and its total contribution is $O(TL^{r-1})$. Indeed, on each block $T/2^{i+1}<m\le T/2^i$ with $2^i\le\sqrt T$, the first bound in \eqref{ar} gives
$O(TL^{r-1}(i+1)2^{-i/2})$. Intersect these blocks with $m>\sqrt T$. For $m\le\sqrt T$ the second bound in \eqref{ar} and the inequality $m^{1/2}\le T^{1/4}$ give the sufficient bound $O(T^{3/4}(1+L)^{K+1})$.

Apply Lemma~\ref{selberg} to the new sum with $\beta=\rho+z$ and $H(s)=G(s,z,\mathbf w)$. After division by $\kappa T L^{\rho-1}/\lambda$ the resulting error is $O(L^{\Rea z-1})$. The replacement of the cumulative mass contributes $O(L^{|z|-1})$, since $\kappa$ is bounded away from zero. Both differences are analytic in the marking variables. Applying Cauchy’s formula in all these variables gives \eqref{generatorform}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{local}]
For $j>0$ apply Cauchy’s formula in $z$ on the circle of radius $j/\ell$. Multiplying the bound for the coefficient of the error in \eqref{generatorform} by $j!/\ell^j$ and using Stirling’s formula gives
\[
 \ll_{K,B}v^{-B}\frac{e^j j!}{L j^j}\ll_{K,B}v^{-B}\frac{\sqrt{j+1}}{L}.
\]
For $j=0$ it suffices to evaluate at zero. If $A_{\rho,v}(z)=\sum_{i\ge0}a_i z^i$, the normalized coefficient of the main term is $\sum_i a_i (j)_i/\ell^i$, where $(j)_i=j(j-1)\cdots(j-i+1)$ and $(j)_0=1$. For $j\ge1$ and $i\ge2$ the difference $j^i-(j)_i$ counts lists with a repeated entry and is at most $\binom i2 j^{i-1}$, by choosing two positions that agree. Since $|a_i|\ll_{K,B} v^{-B}(K+1)^{-i}$, replacing $(j)_i$ by $j^i$ costs $O_{K,B}(v^{-B}/\ell)$. For $j=0$ the main term is already exact.
\end{proof}

\Needspace{10\baselineskip}For fixed $j$ and $v$, we can retain the finite sum before replacing falling factorials by powers. In this case the expression in parentheses in \eqref{localformula} can be written as
\[
 \left(\sum_{i=0}^j a_i\frac{(j)_i}{\ell^i}\right)
 \left(1+O_{j,v}(1/L)\right).
\]
Indeed, the sum tends to $A_{\rho,v}(0)>0$ for either value of $\rho$. This relative error refers to the finite sum. Replacing it by $A_{\rho,v}(j/\ell)$ introduces a separate error.

For fixed $j,v$ in the unrestricted list $I=F_1$ this gives
\[
 \sum_{n\le X}N_{2^j v}(n)\sim
 \frac{G_v(0)}{2Z j!}X\log X\,(\log\log X)^j,\qquad
 G_v(0)=\sum_{\tau(m)=v}\frac1m.
\]
Indeed, at $z=0$ only squares $m$ contribute. In particular, $G_1(0)=1$ and $G_3(0)=\sum_p p^{-2}$. The counts for multiplicities two and three therefore have different orders of growth.

\begin{cor}[Relative error]\phantomsection\label{relative}
Uniformly for $0\le j\le K\ell$ and odd $1\le v\le\log L/\log 2$, the expression in parentheses in \eqref{localformula} may be replaced by
\[
 A_{\rho,v}(j/\ell)
 \left(1+O_K\left(\frac{(1+\log\ell)^{2K+1}}{\ell}\right)\right).
\]
\end{cor}
\begin{proof}
Put $R=K+1$, $S_v=G_v(0)$ and $D=1+\log v$. We first show that
\[
 \max_{|z|\le R}|A_{\rho,v}(z)|\ll_K D^R S_v,\qquad
 \min_{0\le x\le K}A_{\rho,v}(x)\gg_K D^{-K} S_v .
\]
Expand the coefficient $G_v$ over all choices of odd integers $q_p$ with $\prod_p q_p=v$. For $q_p=1$ the local factor is
$(1-1/p)^z\sum_{j\ge0}z^jp^{1-2^j}=1+O_R(p^{-2})$.
The product over any subset of primes is bounded in absolute value on the disk. On $[0,K]$ it is also bounded away from zero by positivity and convergence. For $q_p>1$ use $q_p2^j$ in place of $2^j$ in the sum and factor out $p^{1-q_p}$, keeping the prefactor $(1-1/p)^z$ separate. The remaining sum is bounded in absolute value by $1+C_R p^{-3}$ and is at least one on $[0,K]$. Indeed, $q_p\ge3$, so the tail over $j\ge1$ is majorized by $\sum_{j\ge1}R^j p^{-3(2^j-1)}$.

Suppose that $m$ primes have $q_p>1$. Then $m\le\log v/\log 3$ and
$\prod_{q_p>1}(1-1/p)\ge1/(m+1)$ by comparison with the integers from 2 to $m+1$. This gives the stated powers of $D$ from the factors $(1-1/p)^z$. Setting $z=0$ in the expansion shows that the weights $\prod_{q_p>1}p^{1-q_p}$ sum to $S_v$, so the summation is absolutely convergent. The factor $1/\Gamma(\rho+z)$ is bounded on the disk and positive on the interval.

In the falling factorial argument we may now use $|a_i|\ll_K D^R S_v R^{-i}$. After division by $A_{\rho,v}(j/\ell)$, the error from this replacement is $O_K(D^{2K+1}/\ell)$. For the other error, coming from \eqref{generatorform}, use the direct lower bound $A_{\rho,v}(x)\gg_K 2^{-v}$ on $[0,K]$, obtained by taking $h=v-1$ at $p=2$ and retaining $h=0,1$ at all other primes. With $B=3$ the relative error from this source is
\[
 \ll_K \frac{2^v\sqrt{\ell}}{v^3L}\ll_K\ell^{-1}.
\]
For $v\le\ell/(2\log 2)$ we have $2^v\le\sqrt L$, giving $O_K(\sqrt{\ell/L})$. In the rest of the range $v\gg\ell$ and $2^v\le L$, giving $O_K(\ell^{-5/2})$. The bound includes $j=0$. Since $D\ll1+\log\ell$, this proves the corollary.
\end{proof}

\subsection{The weighted law and two comparisons in total variation}
Give each entry weight $M^\alpha$, where $\alpha\in\mathbb R$ is fixed. After normalization by the total mass, let $P_{jv}$ be the probability that $(J,V)=(j,v)$ and let $P_J,P_V$ be the marginal laws. Put
\[
 b=2^\alpha,\quad \Lambda=b\ell,\quad
 \pi_j=e^{-\Lambda}\frac{\Lambda^j}{j!},\quad J_*=J_\alpha(1)
\]
with $J_\alpha(s)$ as in \eqref{genmoment}. For odd $v$ define
\begin{equation}\label{pDv}
 p_v=\frac{v^\alpha G_v(b)}{J_*},\qquad
 D_v=\frac{\Gamma(\rho+b)v^\alpha}{J_*}A'_{\rho,v}(b),
 \qquad D_\Sigma=\sum_vD_v .
\end{equation}
All sums here converge absolutely by \eqref{cauchy}. The identity $\sum_v v^\alpha G_v(b)=J_*$ follows from
\mbox{$b^{\nu_2(h+1)}(h+1)_{\odd}^{\alpha}=(h+1)^\alpha$}.
To justify the identity, first restrict to finitely many primes. Divide each local series by its contribution from odd part one and pass to the limit by monotone convergence. The product of the factors removed converges to $G_1(b)>0$. Thus $p$ is a probability law.

For $\alpha=0$ we have $p_v=G_v(1)$. Separating the prime powers in $m$ with exponents at least two gives
\[
 G_v(1)=\frac1Z\sum_{\substack{f\ {\rm powerful}\\ V(f)=v}}\frac1f
                 \prod_{p\mid f}(1+1/p)^{-1}.
\]
Here every positive prime exponent of $f$ is at least two, and $f=1$ is allowed. This is the constant in \cite[Theorem 9, (10)]{elma} for a uniformly chosen integer $m$ with weights $\log((h+1)_{\odd})$ and target $\log v$. That theorem gives the count of such integers $m\le y$ as $yG_v(1)+O(\sqrt y\log y)$ uniformly in $v$. For $J$ the weight is already nonzero at $h=1$, and the distribution of $m$ in our list depends on the interval.

For probability measures on a countable set we use $\TV(P,Q)=\tfrac12\sum|P-Q|$. Write $\pi\otimes p$ for the product of the Poisson law $\Pois(\Lambda)$ and the law $p$.

\begin{thm}\label{tv}
For every fixed real $\alpha$, uniformly in the interval $I$,
\begin{equation}\label{firstcor}
 \sum_{j,v}\big|P_{jv}-\pi_j\{p_v+(j/\ell-b)D_v\}\big|
 \ll_\alpha \ell^{-1}.
\end{equation}
Moreover,
\begin{align}
 \TV(P,\pi\otimes p)
 &=\sqrt{\frac{b}{2\pi\ell}}\sum_v|D_v|+O_\alpha(\ell^{-1}),\label{tvref}\\
 \TV(P,P_J\otimes P_V)
 &=\sqrt{\frac{b}{2\pi\ell}}\sum_v|D_v-p_vD_\Sigma|+O_\alpha(\ell^{-1}).\label{tvown}
\end{align}
Both sums of absolute values are strictly positive. For every $\alpha$ the sum in \eqref{tvref} is strictly larger for $\rho=2$ than for $\rho=1$. The sum in \eqref{tvown} is the same for both types of interval. Furthermore, uniformly for odd $v$,
\[
 P_V(v)=p_v+O_\alpha(v^{-3}/L),\qquad \norm{P_V-p}_1\ll_\alpha L^{-1}.
\]
\end{thm}
\begin{proof}
By \eqref{generatorform} with $z=b$ and $B>|\alpha|+3$, the total mass is
\begin{equation}\label{normal}
 \sum_{j,v} B_I(j,v;X)b^j v^\alpha
 =\frac{\kappa T}{\lambda}L^{\rho-1+b}
 \frac{J_*}{\Gamma(\rho+b)}\big(1+O_\alpha(L^{-1})\big).
\end{equation}
Multiply \eqref{localformula} by $b^jv^\alpha$ and divide by \eqref{normal}. For $0\le j\le K\ell$ the result is $\pi_j$ times
\[
 \frac{\Gamma(\rho+b)v^\alpha}{J_*}A_{\rho,v}(j/\ell)
       +O_{\alpha,K}(v^{-3}/\ell).
\]
By \eqref{cauchy} the remainder after the linear term in the Taylor expansion of the first summand at $b$ is $O_{\alpha,K}(v^{-3}(j/\ell-b)^2)$ for $K>b$. Summing with weights $\pi_j$ and then over the odd parts gives $O_\alpha(1/\ell)$ for fixed $K=K(\alpha)$, since for $Z_0\sim\Pois(\Lambda)$ we have $\EE(Z_0/\ell-b)^2=b/\ell$.

For $j>K\ell$ bound $b^j$ above by $2^{-K\ell}(2b)^j$. Applying \eqref{generatorform} at $2b$ with the same weight $v^\alpha$ and normalizing gives $O_\alpha(\exp((b-K\log 2)\ell))$. For the Poisson tail with its linear factor it suffices to use $\EE 2^{Z_0}=e^\Lambda$ and $\EE Z_0 2^{Z_0}=2\Lambda e^\Lambda$. Take $K>2b+2$. This proves \eqref{firstcor}. Appendix~\ref{allorders} derives corrections of any fixed order by a different argument starting from the same Lemma~\ref{generator}.

By $j\pi_j=\Lambda\pi_{j-1}$ the sum of the positive deviations $j-\Lambda$ with weights $\pi_j$ equals $\Lambda\pi_{\floor{\Lambda}}$, even for integral $\Lambda$. Hence
\[
 \tfrac12\sum_j\pi_j|j/\ell-b|
 = b\pi_{\floor{\Lambda}}
 =\sqrt{\frac{b}{2\pi\ell}}+O_\alpha(\ell^{-3/2}).
\]
The reverse triangle inequality now gives \eqref{tvref}. To estimate the odd marginal, set $z=b$ in \eqref{generatorform} before summing over $v$ and divide the weighted mass for this odd part by \eqref{normal}. The error from the denominator is $O_\alpha(p_v/L)$, and that from the numerator after normalization is $O_\alpha(v^{\alpha-B}/L)$. By \eqref{cauchy} both are summable and give the claimed estimates for $P_V$. Summing \eqref{firstcor} over $v$ gives
\[
 \sum_j|P_J(j)-\pi_j\{1+(j/\ell-b)D_\Sigma\}|\ll_\alpha\ell^{-1}.
\]
In the product of the actual marginals we may first replace $P_V$ by $p$, since $\norm{P_J}_1=1$. Subtracting the linear approximation for $P_J\otimes p$ from the one in \eqref{firstcor} then gives \eqref{tvown}. Theorem~\ref{sign} and the paragraph “Dependence on the type of interval” following its proof establish positivity of both sums and compare the two types of interval.
\end{proof}

\subsection{A strict comparison of logarithmic derivatives}
\begin{thm}\label{sign}
For every odd $v>1$ and every $b=2^\alpha>0$,
\begin{equation}\label{signineq}
 \frac{D_v}{p_v}<\frac{D_1}{p_1}.
\end{equation}
For $\rho=2$ we always have $D_1<0$. For $\rho=1$ the function $D_1$ of $b$ has exactly one zero, which lies in $(0,1)$. We have $D_1>0$ before this zero and $D_1<0$ after it.
\end{thm}
\begin{proof}
Let $\psi_0=\Gamma'/\Gamma$. By \eqref{pDv},
\begin{equation}\label{score}
 \frac{D_v}{p_v}=(\log G_v)'(b)-\psi_0(\rho+b).
\end{equation}
For any odd integer $q\ge1$ (here $q$ may be composite), put
\[
 U_{p,q}(z)=\sum_{j\ge0} z^j p^{1-q2^j},\qquad U_p=U_{p,1}.
\]
For $z>0$ the ratio $U_{p,q}/U_p$ is the mean of $p^{-(q-1)2^j}$ under probabilities proportional to $z^j p^{1-2^j}$. For $q>1$ this function of the index is strictly decreasing. The derivative of the mean is its covariance with $j$ divided by $z$, hence strictly negative. Indeed, twice the covariance is the expected product of the corresponding differences for two independent copies.

Expanding the Euler factors gives
\begin{equation}\label{oddexp}
 \frac{G_v(z)}{G_1(z)}
 =\sum_{\prod_p q_p=v}\ \prod_{p:q_p>1}\frac{U_{p,q_p}(z)}{U_p(z)} .
\end{equation}
Here the $q_p$ are positive odd integers and all but finitely many equal one. For example, when $v=3$ the right-hand side is $\sum_p U_{p,3}/U_p$. On compact subintervals of the positive real axis, for $q\mid v$ and $q>1$, the ratio and its derivative are $O_v(p^{-2})$, with a constant also depending on the compact interval. Each term contains at most $\log v/\log 3$ factors. For fixed $v$ there are only finitely many lists of values $q_p>1$ before we assign the primes. Convergence of $\sum_p p^{-2}$ justifies termwise differentiation. For $v>1$ every product has strictly negative derivative. This proves \eqref{signineq}.

Next,
\[
 (\log G_1)'(b)=\sum_p\left(\log(1-1/p)+\frac{U'_p(b)}{U_p(b)}\right).
\]
The ratio of the coefficients of $b^j$ in $U'_p$ and $U_p$ is $(j+1)p^{-2^j}$. The ratio of successive terms is $(j+2)/((j+1)p^{2^j})\le1$, with equality only at $p=2$, $j=0$. Thus the sequence is nonconstant and bounded above by $1/p$. The same covariance argument shows that $U'_p/U_p$ is strictly decreasing. The summands in the last display are negative and, on bounded intervals of $b\ge0$, uniformly $O(p^{-2})$. Since $\psi_0'(x)=\sum_{j\ge0}(x+j)^{-2}>0$, the ratio $D_1/p_1$ is strictly decreasing. It is negative for $\rho+b\ge2$ because $\psi_0(2)=1-\gamma>0$.

For $\rho=1$ its limit as $b\downarrow0$ is
\[
 \gamma+\sum_p(\log(1-1/p)+1/p)>
 \gamma+\sum_{n\ge2}(\log(1-1/n)+1/n)=2\gamma-1>0.
\]
The expression on the left is the Meissel–Mertens constant. The lower bound follows by telescoping and using $\gamma\ge\sum_{j=1}^6 j^{-1}-\log 7>1/2$. This proves all the sign assertions.
\end{proof}

\mhead{Dependence on the type of interval}
Already \eqref{signineq} for $v=3$ rules out both simultaneous vanishing of all the $D_v$ and constancy of $D_v/p_v$. Both sums in Theorem~\ref{tv} are therefore positive.

Write $s_v=D_v/p_v$ for $\rho=1$. Passing to $\rho=2$ decreases each $s_v$ by $a=1/(1+b)$ according to \eqref{score} and leaves $p$ unchanged. In \eqref{tvown} centering cancels the shift. For \eqref{tvref} we use
\[
 s_v\le s_1\le\gamma-\log 2+\tfrac12-\frac{b}{1+b}<\frac a2 .
\]
Indeed, in the sum over primes keep only the term at $p=2$ and use $U'_2/U_2\le1/2$. In the series $\psi_0(1+b)=-\gamma+\sum_{j\ge1}b/(j(j+b))$ keep the first term after the constant. Finally, $\gamma<\sum_{j=1}^5j^{-1}-\log 5<\log 2$, since $\log 10=3\log 2+\log(5/4)>6(1/3+1/81)+2/9>137/60$ by the power series for $\operatorname{artanh}$. Thus $|s_v-a|>|s_v|$ for every $v$. If $b\ge1$, we have $s_v<0$ for every $v$ and the increase in the sum is exactly $a$.

\begin{remark}[Equality of the two constants]
For near intervals there exists $b\in(0,b_0)$ for which the sums in \eqref{tvref} and \eqref{tvown} agree. Here $b_0$ is the unique zero in Theorem~\ref{sign}. Indeed, both sums are continuous for $0<b\le1$ by \eqref{cauchy} and the identity $J_*=\sum_v v^\alpha G_v(b)$, with $J_*\ge G_1(b)$. As $b\downarrow0$ we have $\alpha\to-\infty$, so the contributions of $v>1$ to $\sum p_v$ and $\sum |D_v|$ vanish by dominated convergence. The first sum of absolute values in Theorem~\ref{tv} tends to the positive limit $\lim_{b\downarrow0}s_1$ and the second tends to zero.

At $b_0$ we have $D_1=0$ and $D_v<0$ for $v>1$. Hence the first sum equals $-D_\Sigma$. The second is at least $2p_1(-D_\Sigma)$, since the centered terms sum to zero. For $\alpha\le0$,
\[
 p_1=\prod_p\frac{U_p(b)}{\sum_{h\ge0}(h+1)^\alpha p^{-h}}
 \ge\prod_p\frac{1+b/p}{1+b/(p-1)}
 \ge\prod_p(1-p^{-2})=1/Z>1/2.
\]
The first inequality uses $(h+1)^\alpha\le b$ for $h\ge1$. For the second, each fraction decreases as a function of $b\le1$. Thus at $b_0$ the second sum exceeds the first. Continuity therefore gives at least one point of equality in $(0,b_0)$. We have not proved uniqueness of this point.
\end{remark}

\Needspace{9\baselineskip}\begin{cor}
Under the same sampling rule,
\[
 \left(\frac{\log M/\log 2-b\ell}{\sqrt{b\ell}},V\right)
 \quad\Longrightarrow\quad \mathcal N(0,1)\otimes p .
\]
\end{cor}
\begin{proof}
By \eqref{tvref} we may replace $(J,V)$ by an independent pair with laws $\pi,p$ at a cost of $o(1)$ in the probability of any event. Apply the central limit theorem for Poisson variables with a growing mean to the first coordinate. The extra term $(\log V/\log 2)/\sqrt{b\ell}$ tends to zero in probability because $p$ is fixed.
\end{proof}

In \cite[Theorem 3.11 and §4.5]{cdmn} the derivatives of the factor multiplying the Poisson exponential play a similar role. The total variation norm there is twice our distance. For \eqref{tvref} and \eqref{tvown} we need both summability over $v$ and the strict inequality \eqref{signineq}.

\section{Concluding remarks}\label{end}
In the pooled list, an area has weight equal to the number of admissible distances for $\alpha=0$ and to the number of admissible pairs for $\alpha=1$. A third rule is to choose an area with a nonempty list uniformly, then choose one of its distinct distances uniformly. For instance, for $X\ge12$ and unrestricted ratios, the probabilities of choosing areas 6 and 12 are in the proportions $4:7$, $6:15$ and $1:1$, respectively.\par Fix $n>1$ and choose uniformly from all distinct ratios of divisors, including one and both orientations. By \eqref{formal}, the normalized multiplicity $M/\tau(n)$ is a product of independent random variables taking the values
\[
 \frac1{h+1},\frac2{h+1},\ldots,\frac{h}{h+1},1
 \quad\text{with probabilities}\quad
 \frac2{2h+1},\frac2{2h+1},\ldots,\frac2{2h+1},\frac1{2h+1}
\]
respectively, one variable for each $p^h\parallel n$. To recover the multiplicity law for distinct positive distances, discard the unit ratio and renormalize. Reciprocal ratios have the same multiplicity.

For the unrestricted sum of coincidences, Theorem~\ref{mean} gives an error of $O_\eps(X^{7/12+\eps})$. For two shrinking intervals near one, a different phenomenon governs the error. The jumps at rational endpoints explain why the square of the logarithm persists in \eqref{critical}. How much of this error survives averaging over the width? For the local limit theorem, it remains to determine how far the relative estimate extends beyond $v\le \ell/\log 2$. Finally, for an area chosen uniformly, what is the distribution of the multiplicity of the smallest positive distance? This requires counting the realizations of the first point in the problem of divisor ratios near one.

\mhead{Use of artificial intelligence}
The author posed the problem and supplied the research materials. ChatGPT (OpenAI) searched the literature, derived the formulas, developed the proofs, wrote and ran the programs, and drafted the manuscript. It also checked the arguments and computations, translated the manuscript into English and compared the two versions. Claude, Gemini and DeepSeek provided two rounds of review, with coverage varying by model and section. Gemini’s separate review of the proof of Theorem~\ref{strong} covered all of Appendix~\ref{mellin}. ChatGPT evaluated the reports, repeated the relevant checks and revised the text and proofs. There has been no independent human review.

\appendices
\section{Support distances between rectangular ears}\label{geometry}
In this appendix we consider only nontrivial rectangles $\mathsf P_d$, with $1<d<n$. Let $G'_n$ be the graph obtained by deleting all these rectangles, and let $\Sigma_n$ be the subgraph induced by the union of their neighbor sets, the \emph{support zone}. By \cite[Definition 4.3]{ears} the support distance between two ears is measured in $G'_n$. The zone $\Sigma_n$ may be disconnected. All rectangles, including the single row and column, form the stratum of partitions with one distinct part size \cite[Proposition 5.4]{support}. For the edges within that stratum see \cite[Proposition 6.3]{support}.

For $\mathsf P_d=(w^d)$ with $w=n/d$ the two neighbors are
\[
 \alpha_d=(w+1,w^{d-2},w-1),\qquad \beta_d=(w^{d-1},w-1,1).
\]
Indeed, after removing the bottom right cell, the only alternatives to putting it back are to extend the first row or start a new one. The two neighbors are nonrectangular and adjacent. The edge $\{\alpha_d,\beta_d\}$ is the \emph{support edge}, or base, of the rectangular ear rooted at $\mathsf P_d$.

\begin{prop}[Problem 4.12 of \cite{ears}]
Let $1<d<e<n$ be divisors of $n$, and put $w=n/d$, $v=n/e$ and $x=n-dv$. The matrix of distances in $G'_n$, with rows indexed by $\alpha_d,\beta_d$ and columns by $\alpha_e,\beta_e$ in that order, is
\begin{equation}\label{matrix}
 \begin{pmatrix}x-1&x\\x-2&x-1\end{pmatrix}.
\end{equation}
The unique minimizing pair is $\beta_d,\alpha_e$. The number of paths of length $x-2$ between the support edges is
\[
 F(d,w-v)F(e-d,v),\qquad
 F(r,s)=\frac{(rs)!}{\prod_{i=0}^{r-1}\prod_{j=0}^{s-1}(i+j+1)}.
\]
If the roots coincide, the matrix has zeros on the diagonal and ones off it. Both diagonal pairs attain the minimum, giving two paths of length zero.
\end{prop}
\begin{proof}
Any path through a deleted root as an internal vertex can be shortened along its support edge. Thus every shortest path between surviving vertices survives the deletion. The rectangle $I=\mathsf P_d\cap \mathsf P_e$, consisting of $d$ rows of length $v$, lies in all four diagrams. Outside it, the cell $(d+1,1)$ of $\beta_d$ belongs to both neighbors of $\mathsf P_e$, and the cell $(1,v+1)$ of $\alpha_e$ belongs to both neighbors of $\mathsf P_d$. There are no other common cells outside the rectangle for any of the four comparisons. These cells persist even if $e=d+1$ or $w=v+1$, since $d,v\ge2$. Lemma~\ref{cell} gives \eqref{matrix}.

Deleting the first and last steps gives a bijection from shortest paths between $\mathsf P_d$ and $\mathsf P_e$ to paths of minimum length between their support edges. If $x=2$, a single vertex remains. The two diagram differences are rectangles of dimensions $d\times(w-v)$ and $(e-d)\times v$. Lemma~\ref{cell} and the hook-length formula \cite{frt} give the stated product.
\end{proof}

\mhead{The full support-corridor set}
We take the union of all paths attaining the minimum over the two support edges. Each such path is a support corridor. For coincident roots the union consists of two single-vertex paths. For distinct roots put $T_0=\mathsf P_d\cup \mathsf P_e$. Counting cells gives, for any diagram $U$ of area $n$,
\[
 d(\mathsf P_d,U)+d(U,\mathsf P_e)-x=|I\setminus U|+|U\setminus T_0|.
\]
Thus the vertices on the minimizing paths between the support edges \cite[Definition 4.5]{ears} are exactly the order ideals $I\subseteq U\subseteq T_0$ of area $n$ other than the two roots. All these paths have the same endpoints, so their union is connected. The number of its vertices at distance $j$ from $\mathsf P_d$, for $1\le j<x$, is
\[
 \big([q^{x-j}]\,\mathcal G_{d,w-v}(q)\big)
 \big([q^j]\,\mathcal G_{e-d,v}(q)\big),\qquad
 \mathcal G_{r,s}(q)=\prod_{i=1}^r\frac{1-q^{s+i}}{1-q^i}.
\]
Indeed, each cell in one of the two rectangles outside $I$ is incomparable with every cell in the other. We choose ideals of sizes $x-j,j$ independently in the two rectangles. Splitting the ideals according to whether they contain a full row gives the recurrence $\mathcal G_{r,s}=\mathcal G_{r,s-1}+q^s\mathcal G_{r-1,s}$ with boundary values one when $rs=0$. The displayed product satisfies the same recurrence and boundary conditions. Between consecutive layers a cell moves from the first rectangle to the second. Every such edge extends to a shortest path, since the layer index increases by one. The induced graph on the same vertices can also have edges corresponding to transfers within one rectangle. Such edges stay in one layer and lie on none of the minimizing paths.

\mhead{Structure of the support zone}
For $n=6$ the zone is a path on three vertices. For $n=12$ it is a path on four vertices together with two isolated edges. In every other case with $n>1$ it consists of $\tau(n)-2$ disjoint edges. It is empty for 1 and for primes. A nonempty zone is connected precisely when $n=6$ or $n=p^2$ for a prime $p$.

Indeed, two different support edges can meet or be joined by an edge only if $x\le3$. By \eqref{xy}, writing $d=ta$ and $e=tb$ gives $x=ma(b-a)$. If $a=1$, then $1<t<m$ and $t\mid m$, whence $m\ge4$. For $a\ge2$ the only possibilities are $m=1$ and $(a,b)=(2,3),(3,4)$. In the first case the support edges share the endpoint $(3,2,1)$. In the second a single extra edge joins them. The rest follows from \eqref{matrix}.

In the terminology of \cite[§2.1, Definition 2.1]{ears}, the \emph{left edge} consists of two-row shapes and the \emph{right edge} of two-column shapes. An endpoint lies on the left precisely when it is $\alpha_d$ with $d=2$, and on the right precisely when it is $\beta_d$ with $w=2$. Both endpoints lie on the main chain of hooks for $n=4$, and no others do. The zone meets the self-conjugate axis only at $(3,2,1)$ for $n=6$. Indeed, self-conjugacy of $\alpha_d$ requires $d=w+1$. For $w\ge3$ the second row has length $w$, less than the height $w+1$ of the second column. The case of $\beta_d$ follows by conjugation. This answers the parts of Problem 4.11 of \cite{ears} concerning the induced graph, connectivity and direct intersections. We do not address other relations with the side framework or the axis.

\section{Convolution of two measures}\label{convapp}
\begin{lem}\label{convolution}
Let $\mu_i$ be positive locally finite measures on $[1,\infty)$ for $i=1,2$. Suppose that for $x\ge1$,
\[
 M_i(x)=\mu_i([1,x])=F_i(x)+R_i(x),\qquad
 F_i(x)=xP_i(\log x),\quad R_i(x)\ll_\eps x^{b_i+\eps},\quad 0\le b_i<1.
\]
Here the $P_i$ are polynomials. For $\Rea s>1$ put $A_i(s)=\int x^{-s}\dd\mu_i(x)$. Then for $UV=T$ with $U,V\ge1$,
\begin{equation}\label{hyp}
 \int_{xy\le T}\dd\mu_1(x)\dd\mu_2(y)
 =\Res_{s=1}\frac{T^s} s A_1(s)A_2(s)
 +O_\eps\big(T^\eps(UV^{b_2}+U^{b_1}V)\big).
\end{equation}
The estimate is uniform for fixed $b_i$, common bounds on the degrees and coefficients of the polynomials, and common implied constants in the remainder estimates.
\end{lem}
\begin{proof}
We integrate over $xy\le T$. The regions $x\le U$ and $y\le V$ cover the domain and overlap in $[1,U]\times[1,V]$. In the first integral replace $M_2(T/x)$ by $F_2(T/x)$ and proceed symmetrically in the second. The error has the required order, since
\mbox{$\int_{[1,U]} x^{-b_2}\dd\mu_1(x)\ll_\eps U^{1-b_2+\eps}$} by partial summation. The same bound allows us to replace $M_1(U)M_2(V)$ by $F_1(U)F_2(V)$ in the overlap. In intermediate estimates we take sufficiently small fractions of $\eps$.

Let $H_i$ be the transforms restricted to the closed intervals from 1 to $W_1=U$ and $W_2=V$, respectively. Splitting off the open tail and writing $W=W_i$ gives $A_i=H_i+D_i+E_i$, where
\begin{align*}
 D_i(s)&=W^{1-s}\sum_{j\ge0}\frac{(P_i+P_i')^{(j)}(\log W)}{(s-1)^{j+1}},\\
 E_i(s)&=-W^{-s}R_i(W)+s\int_W^\infty R_i(x)x^{-1-s}\dd x .
\end{align*}
These formulas follow by integrating $\dd F_i$ directly and $\dd R_i$ by parts. The sum in $D_i$ is finite. The term $-W^{-s}R_i(W)$ uses the value at the closed endpoint, so an atom at $W$ is counted only in $H_i$. Each fixed derivative of $E_i$ at 1 is $O_\eps(W^{b_i-1+\eps})$.

By \eqref{AI} applied to $\mu_i$ we have $F_i(x)=\Res_{s=1} x^s A_i(s)/s$. Hence the two modified integrals together correspond to the residue with factor
\[
 H_1 A_2 + A_1 H_2
 =A_1 A_2+H_1 H_2-(D_1+E_1)(D_2+E_2).
\]
The products $H_1 H_2,E_1 E_2$ are regular at 1. By the derivative bounds, the mixed terms containing one $E_i$ contribute within the error in \eqref{hyp}. In $T^sD_1D_2/s$ the exponentials cancel. The resulting rational function is $O_T(|s|^{-3})$ at infinity and has possible poles only at 0 and 1. Since $D_i(0)=-F_i(W_i)$ by telescoping, its residue at zero is $F_1(U)F_2(V)$. The residues sum to zero. With the minus sign in the displayed identity, the residue at 1 therefore cancels the subtraction of the rectangle.
\end{proof}

\section{The remainder in the asymptotic formula for the profile}\label{mellin}
\subsection{The Mellin transform}
For $\Rea s>1$ the definition of $\nu_\infty$ gives
\[
 A_\infty(s)=\sum_{i\ge1}\frac{\varphi(i)}i\int_i^\infty z^{-2s}\dd z
 =\frac{\zeta(2s-1)}{(2s-1)\zeta(2s)}.
\]
Here we used $\varphi(i)=i\sum_{d\mid i}\mu(d)/d$. Applying \eqref{conv} with the two limiting measures and integrating the cumulative mass gives
\begin{equation}\label{mellinform}
 \int_1^\infty\frac{\Psi(H)}{H^{s+1}}\dd H
 =F(s):=\frac{\zeta(s)^2\zeta(2s-1)^2}
 {s(2s-1)^2\zeta(2s)^2}.
\end{equation}
The same calculation at the real argument $\Rea s>1$ proves absolute convergence. On the line $\Rea s=2$ we have $F(s)\ll(1+|\Im s|)^{-3}$. Extend $e^{-2u}\Psi(e^u)$ by zero for $u<0$. This continuous function and its Fourier transform $F(2+it)$ are integrable, so Fourier inversion gives
$\Psi(H)=(2\pi i)^{-1}\int_{2-i\infty}^{2+i\infty}F(s)H^s\dd s$.

At $s=1/2$ the product $(2s-1)\zeta(2s)$ tends to one. Hence $F$ is regular there, with $F(1/2)=\zeta(1/2)^2/2$. In the closed strip $1/2\le\Rea s\le2$ the only pole is at 1 and has order four. Indeed, the Euler product excludes zeros of the zeta function to the right of 1. To exclude zeros on the boundary we use, for $\sigma>1$,
\[
 \zeta(\sigma)^3|\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|\ge1 .
\]
It follows from $3+4\cos u+\cos(2u)\ge0$ by taking logarithms of the Euler products. A zero at $1+it$ with $t\ne0$ would force the left-hand side to tend to zero as $\sigma\downarrow1$.

\subsection{The logarithm in a zero-free region}\label{zeroregion}
For $V\ge3$ put $w(V)=(\log V)^{-2/3}(\log\log V)^{-1/3}$. By \cite[Theorem 1.1, (1.5)]{mty}, for $|t|=V\ge3$ there are no zeros in $\sigma\ge1-w(V)/55.241$. The precise constant will play no role.

\begin{lem}\label{logbound}
There is an absolute constant $a>0$ such that, for sufficiently large $V=|t|$, the branch obtained by horizontal continuation from the half-plane of absolute convergence satisfies
\[
 |\log\zeta(\sigma+it)|\ll
 \begin{cases}
 w(V)\log V+\log\log(3V),&\sigma\ge1-aw(V),\\
 \log\log(3V),&\sigma\ge1-a/\log V .
 \end{cases}
\]
In particular, $1/\zeta(\sigma+it)\ll_\eps V^\eps$ in the first region.
\end{lem}
\begin{proof}
Choose $a>0$ with $3a<1/55.241$, for example $a=1/200$. Take $h=aw(V)$ or $a/\log V$. The disk of radius $5h$ centered at $1+2h+it$ has leftmost real part $1-3h$. Since $w(V+O(1))\sim w(V)$ uniformly for bounded shifts and $1/\log V=o(w(V))$, the disk contains no zeros or poles for sufficiently large $V$. Choose the logarithm in this disk by its value at the center. Its absolute value there is at most $\log\zeta(1+2h)\ll\log\log(3V)$.

Euler summation up to $N=\floor V$ gives, for $\sigma'>0$ and $s'=\sigma'+it'$ with $s'\ne1$,
\[
 \zeta(s')=\sum_{n\le N}n^{-s'}+\frac{N^{1-s'}}{s'-1}
          +O\big((1+|s'|/\sigma')N^{-\sigma'}\big).
\]
Throughout the larger disk this gives $|\zeta(s')|\ll V^{3h}\log(2V)$, so $\Rea\log\zeta(s')\ll h\log V+\log\log(3V)$. By the Borel–Carathéodory theorem the same bound holds for the absolute value of the logarithm in the disk of radius $4h$. More explicitly, for $f=\log\zeta$ and center $z_0$, on the smaller disk we have $|f|\le8\max\Rea f+9|f(z_0)|$, where the maximum is taken over the larger disk. Uniqueness identifies this branch with the horizontal continuation. To the right of the center the absolutely convergent logarithmic series suffices. The reciprocal bound follows from $w(V)=o(1)$.
\end{proof}

For the second bound alone, used in Appendix~\ref{sd}, the classical zero-free region of width comparable to $1/\log V$ suffices \cite[Theorem 1.3, (1.7)]{mty}. The wider region enters the second contour shift below.

\subsection{Two contour shifts}
\begin{proof}[Proof of Theorem~\ref{strong}]
Write $s=\sigma+it$ and $V=|t|$. In a fixed vertical strip at large $V$, the multiplier in the functional equation
\[
 \zeta(s)=\pi^{s-1/2}\frac{\Gamma((1-s)/2)}{\Gamma(s/2)}\zeta(1-s)
\]
has absolute value $\asymp V^{1/2-\sigma}$ by Stirling’s formula \cite[§5.11, (25.4.3)–(25.4.4)]{dlmf}. On the boundary lines $-1/8,9/8$ we obtain upper bounds with exponents $5/8$ and 0, respectively. Applying the three-lines theorem to
$\zeta(z)(z-1)e^{(z-it)^2}/(z+2)$ gives, for $1/2-h\le\sigma\le2$ and $0\le h\le1/16$,
\[
 |\zeta(s)|\ll V^{5/16+h/2}.
\]
Indeed, on the vertical boundaries the Gaussian factor localizes the height near $t$, and for $\sigma\ge9/8$ the Dirichlet series suffices. Polynomial growth in the intervening strip follows from Euler summation and the functional equation.

For $\sigma'\in[1/2,3]$ the same Euler summation formula at height $2V$ gives
$|\zeta(\sigma'+2it)|\ll V^{(1-\sigma')_+}\log(2V)$.
For $-2h\le\sigma'<1/2$ apply it to $1-\sigma'-2it$ and use the functional equation. Thus
\[
 |\zeta(2s-1)|\ll V^{1/2+2h}\log(2V).
\]
When $2\sigma\ge1-aw(2V)$, apply Lemma~\ref{logbound} with exponent $\eps/4$ to each of the two factors $1/\zeta(2s)$ and use $\log^2(2V)\ll_\eps V^{\eps/2}$. In the same strip $\sigma\ge1/2-h$ this gives
\[
 |F(s)|\ll_\eps V^{2(5/16+h/2)+2(1/2+2h)-3+\eps}
 =V^{-11/8+5h+\eps}.
\] In particular, taking $\eps=1/32$ and $h\le1/100$ gives the bound $O(V^{-5/4})$ with an absolute constant.

First put $h=0$ and shift the entire line of inversion to $1/2$. The horizontal integrals tend to zero for each fixed $H$. Using $\zeta(1+2z)=W(2z)/(2z)$, we obtain the residue $H\mathcal P_3(\log H)$ in \eqref{profilepoly} at the pole at one. The remaining integral converges absolutely. At this stage the Riemann–Lebesgue lemma already gives a remainder of $o(\sqrt H)$.

Now put $L=\log H$, $E=L^{3/5}(\log L)^{-1/5}$, $T=\exp E$ and $h=a_0 w(2T)$ with $0<a_0\le a/2$ fixed. Shift only the segment $|t|\le T$ of the line $1/2$ to $1/2-h$. At sufficiently large heights with $|t|\le T$ we have $2h\le aw(2|t|)$ by monotonicity of $w$. At bounded heights we use compactness and the absence of zeros on the line of real part one, recalling the removable singularity at $1/2$. Thus for sufficiently large $H$ the rectangle swept out by the shift contains no poles, and $F$ is uniformly bounded at bounded heights.

On the line $1/2$ the two tails together contribute $O(\sqrt H\,T^{-1/4})$. The two new horizontal segments contribute $O(\sqrt H\,hT^{-5/4})$ and the new vertical segment contributes $O(\sqrt H\,e^{-hL})$. Since $\log T=E$ and $hL\asymp E$, all three estimates give \eqref{profileexp} for some $c>0$. Increasing the implied constant covers the remaining compact range of $H\ge e^e$.
\end{proof}

\section{A special case of the Selberg–Delange method}\label{sd}
We need uniformity over a bounded set of complex exponents, including zeros of the reciprocal gamma function. We give a direct proof of the version we use. For a more general setting with explicit parameters see \cite[Appendix A]{chang}.

\begin{lem}\label{selberg}
Suppose that for $\Rea s>1$,
\[
 F(s)=\sum_{n\ge1}a_n n^{-s}=\zeta(s)^\beta H(s),
 \qquad |\beta|\le A,\qquad |a_n|\le d_k(n),
\]
where $k\ge1$ is a fixed integer and $H$ is holomorphic in a neighborhood of the half-plane $\Rea s\ge3/4$ with $|H(s)|\le M$ on that closed half-plane. For $\Rea s>1$ we define $\zeta(s)^\beta$ using the logarithm given by the Euler product for $\zeta$. For every fixed integer $N\ge0$, with $L=\log x$, we have uniformly as $x\to\infty$,
\begin{equation}\label{selbergformula}
 \sum_{n\le x}a_n=x L^{\beta-1}
 \left(\sum_{j=0}^N \frac{h_j(\beta)}{\Gamma(\beta-j)L^j}
              +O_{A,k,M,N}(L^{-N-1})\right),
 \quad h_j(\beta)=[w^j]\frac{W(w)^\beta H(1+w)}{1+w}.
\end{equation}
The notation $h_j(\beta)$ suppresses the dependence on $H$. Division by the gamma function means multiplication by the entire function $1/\Gamma$.
\end{lem}
\begin{proof}
\emph{Smoothing.}
Put $T_0=e^{\sqrt L}$ and $U=e^{\sqrt L/2}$. Introduce a weight $w_0(n/x)$ with the properties used in the proof of Theorem~\ref{mean}, including \eqref{weight}. By Cauchy–Schwarz the cost of replacing the sharp cutoff is at most
\[
 (1+x/U)^{1/2}\Big(\sum_{n\le2x}d_k(n)^2\Big)^{1/2}
 \ll_k xU^{-1/2}(1+L)^{k^2}.
\]
Here $d_k(n)^2\le d_{k^2}(n)$. Indeed, two weak compositions of an exponent $h$ into $k$ parts can be realized as the row and column sums of a nonnegative integer matrix of size $k\times k$. Fill successive rows in column order up to the remaining column sums. Different pairs give different matrices. To bound the sum of $d_{k^2}$, sum over all but one factor with harmonic weights.

\Needspace{6\baselineskip}\emph{Shifting the contour.}
The smoothed sum is the integral of $x^s F(s)\widehat w_0(s)/(2\pi i)$ on the line $1+2/L$. Truncation at height $T_0$ costs $O_{j,k}(x(1+L)^k(U/T_0)^j)$ by absolute convergence and~\eqref{weight}. Shift the segment to the line $1-c/\log T_0$, cutting the rectangle along the real axis from its left edge to 1. Fix $0<c\le a$ with $a$ as in Lemma~\ref{logbound} and take $L$ sufficiently large. At large heights $|t|\le T_0$ we have $c/\log T_0\le a/\log|t|$. At bounded heights, compactness and the absence of zeros on $\Rea s=1$ give a fixed zero-free neighborhood, using $W(0)=1$ near the pole. Thus the rectangle contains no zeros of $\zeta$. Continue the branch of the logarithm from the right of the rectangle. Near 1 it equals
$\log W(s-1)-\log(s-1)$, where $\log W(0)=0$ and $|\arg(s-1)|<\pi$.

On the new vertical and horizontal segments we have $|\zeta(s)^\beta|\ll_A (1+L)^{C_A}$. At large heights this follows from the second bound of Lemma~\ref{logbound}. Near one the new vertical line satisfies $|s-1|\ge c/\sqrt L$. The local expression then gives $|\zeta(s)^\beta|\ll_A L^{A/2}$, since $|\arg(s-1)|\le\pi$. On the remaining bounded ranges of height the continued logarithm is uniformly bounded by compactness. By \eqref{weight} the vertical segment contributes $O(x(1+L)^{C_A+1}e^{-c\sqrt L})$ and the two horizontal segments contribute $O(x(1+L)^{C_A}/T_0)$, with implied constants also depending on $M$. The logarithm arising from the vertical integral is absorbed by the extra power of $1+L$.

\emph{The Hankel contour.}
There remain the two banks of the cut and the circle $|w|=1/L$, where $w=s-1$. Follow the lower bank to the circle, traverse it counterclockwise and return along the upper bank. For fixed $x$ the values on the upper and lower banks, respectively, are
\[
 \lim_{\epsilon\downarrow0}\zeta(1-r\pm i\epsilon)^\beta
 =W(-r)^\beta r^{-\beta}e^{\mp i\pi\beta},
 \qquad 0<r\le c/\sqrt L .
\] Here $|w|\le c/\sqrt L$ and $\widehat w_0(s)=1/s+O(U^{-1})$. The error in replacing the transform by the reciprocal of its argument contributes $O_{A,M}(x L^{\Rea\beta-1}/U)$. Indeed, substitute $v=Lw$ and use $|w^{-\beta}|\le e^{\pi A}|w|^{-\Rea\beta}$. On the rays the exponential $e^{-|v|}$ is integrated from $|v|=1$ onwards against at most a fixed power of the radius.

Take a fixed disk $|w|\le r_0<1/4$ on which $W$ has no zeros. There $|H(1+w)|\le M$, and the branch of $\log W$ vanishing at zero is bounded. On the concentric disk of half the radius, Cauchy’s formula gives the uniform expansion
\[
 \frac{W(w)^\beta H(1+w)}{1+w}
 =\sum_{j=0}^Nh_j(\beta)w^j+O_{A,M,N}(|w|^{N+1}).
\]
The same substitution bounds the contribution of the remainder by $O(xL^{\Rea\beta-N-2})$. For each polynomial term extend the rays from $-c\sqrt L$ to $-\infty$ at exponentially small cost. By Hankel’s formula \cite[(5.9.2)]{dlmf},
\[
 \frac{1}{2\pi i}\int_{\HH} e^v v^{j-\beta}\dd v
 =\frac1{\Gamma(\beta-j)}.
\]
The radius is one and both sides are entire in $\beta$. When $\beta-j=0,-1,\ldots$, the integral vanishes. No division by the leading coefficient or adjustment to the error estimate is needed. Collecting terms gives \eqref{selbergformula}.
\end{proof}

\clearpage
\section{Poisson corrections of arbitrary fixed order}\label{allorders}
Extend $\pi_j$ by zero to negative indices. For a sequence $u$ put $(\nabla u)_j=u_{j-1}-u_j$. The corrections are signed measures and may assign negative mass to individual points.

\begin{prop}
In the notation of Section~\ref{law}, for each fixed integer $r\ge0$, uniformly in $I$,
\begin{equation}\label{poissum}
 \sum_{j,v}\left|P_{jv}-\sum_{k=0}^r
 \frac{b^k\Gamma(\rho+b)v^\alpha}{k!\,J_*}
 A^{(k)}_{\rho,v}(b)(\nabla^k\pi)_j\right|
 \ll_{\alpha,r}\ell^{-(r+1)/2}.
\end{equation}
\end{prop}
\begin{proof}
As in the proof of \eqref{normal}, take $B>|\alpha|+3$ in \eqref{generatorform}. Set $z=bu$, multiply by $v^\alpha$ and divide by the total mass in \eqref{normal}. The resulting error contains the factor $v^{\alpha-B}\le v^{-3}$, and \eqref{cauchy} gives the same decay for the contribution from the denominator. On the disk $|u|\le1+1/\Lambda$ we have $L^{b(|u|-1)}\le e$. Hence
\[
 \sum_j P_{jv}u^j=e^{\Lambda(u-1)}F_v(u)+O_\alpha(v^{-3}/L),
 \qquad F_v(u)=\frac{\Gamma(\rho+b)v^\alpha}{J_*}A_{\rho,v}(bu).
\]
The error bound applies to the analytic difference. By Cauchy’s estimate the sum of the absolute values of its coefficients is $O_\alpha(v^{-3}(1+\Lambda)/L)$, since the geometric series with ratio $(1+1/\Lambda)^{-1}$ sums to $1+\Lambda$. Summing over odd $v$ gives $O_\alpha((1+\Lambda)/L)$, which is smaller than every fixed negative power of $\ell$.

Expand $F_v$ at $u=1$ through degree $r$. The remainder is $(u-1)^{r+1}H_v(u)$, where $H_v$ is analytic and $|H_v(u)|\ll_{\alpha,r} v^{-3}$ for $|u|\le2$. Indeed, the singularity at one is removable. On the circle of radius two about zero use \eqref{cauchy} and $|u-1|\ge1$, then apply the maximum modulus principle. Cauchy’s estimate gives the same bound for the sum of the absolute values of the coefficients of $H_v$. Multiplication of the generating function by $(u-1)^k$ acts on the coefficients as $\nabla^k$.

It remains to prove
\begin{equation}\label{poissonbound}
 \sum_{j\ge0}|(\nabla^k\pi)_j|\le\sqrt{k!}\,\Lambda^{-k/2}.
\end{equation}
Put $C_k(j)=(\nabla^k\pi)_j/\pi_j$. Since $\pi_{j-i}/\pi_j=(j)_i/\Lambda^i$, we have
\[
 \sum_{k\ge0}C_k(j)\frac{t^k}{k!}=e^{-t}(1+t/\Lambda)^j .
\]
Averaging the product of two such series with parameters $t,w$ over $j\sim\Pois(\Lambda)$ gives $e^{tw/\Lambda}$. Comparing coefficients of $t^kw^k$ yields $\EE C_k(j)^2=k!/\Lambda^k$. Cauchy–Schwarz proves \eqref{poissonbound}. Apply this bound with $k=r+1$ to the remainder and bound the norm of the convolution by the product of the norms. Summing over $v$ gives \eqref{poissum}.
\end{proof}
In particular, $b(\nabla\pi)_j=(j/\ell-b)\pi_j$. Thus for $r=1$, formula \eqref{poissum} yields \eqref{firstcor} without a separate tail estimate in $j$.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\begingroup\small
\renewcommand{\refname}{References}

\noindent For works listed with an \textup{arXiv} identifier, internal references follow the indicated preprint version.
\endgroup

\end{document}